\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.75in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The mean chord inequality for closed plane curves and its sharp exponent},
 pdfauthor={Zhan Yang and Jianfeng Huang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\randommoment}{\mathcal{M}}
\newcommand{\sinc}{\operatorname{sinc}}
\numberwithin{equation}{section}
\title[The mean chord inequality and its sharp exponent]{The mean chord inequality
for closed plane curves and its sharp exponent}
\author{Zhan Yang}
\author{Jianfeng Huang}
\date{}
\AtBeginDocument{{\setbox0=\hbox{\textsuperscript{1}}}}
\begin{document}
\begin{abstract}
Among closed curves of length \(L\) in Euclidean space, the
circle uniquely maximizes the mean \(p\)-th power of the chord
length at every fixed arclength separation for \(0<p\le3\).
This range is sharp at half the perimeter. If the length of
the half-perimeter chord has period \(L/k\) in the arclength
parameter, with \(k\ge2\) even, the sharp exponent at this
separation is \(k^2-1\). The proof compares the radial and
angular motion of the chord vector. For two points chosen
independently and uniformly in arclength, the circle uniquely
maximizes the mean \(p\)-th power of their distance
for \(0<p\le3+10^{-4}\).
\end{abstract}
\maketitle

\section{Introduction}
Let \(\gamma:\R/L\Z\to\R^n\), \(n\ge2\), be a closed absolutely
continuous curve parametrized by arclength. For \(0<u\le L/2\) put
\[
 D_p(u)=\frac1L\int_0^L|\gamma(s+u)-\gamma(s)|^p\,ds,\qquad
 c_L(u)=\frac L\pi\sin\frac{\pi u}{L}.
\]
On the circle traversed once, every chord at separation \(u\)
has length \(c_L(u)\). We determine the largest power for which
the circle maximizes \(D_p(u)\) simultaneously at all separations.

\begin{theorem}\label{th:main}
For every closed unit-speed plane curve of length \(L\),
\begin{equation}\label{eq:main}
 D_p(u)\le \left(\frac L\pi\sin\frac{\pi u}{L}\right)^p,
 \qquad 0<p\le3,\quad 0<u\le L/2.
\end{equation}
Equality for any one pair \((p,u)\) holds precisely for a circle
traversed once. For each \(p>3\) there are ellipses of length \(L\)
arbitrarily close to the circle for which \eqref{eq:main} fails
at \(u=L/2\).
\end{theorem}

Majorization gives the same result in \(\R^n\)
(Corollary~\ref{cor:space}). The example at \(L/2\) leaves open
the optimal range at a prescribed shorter separation.

L\"uk\H{o}~\cite{Luko} studied mean chords of closed curves and
equilateral polygons. The quadratic inequality appears in the
work of Abrams et al.~\cite[Theorem~2.2]{AbramsEtAl2003} on knot
energies and of Exner, Harrell and Loss~\cite[Proposition~2.1
and Theorem~2.2]{EHL} on spectral isoperimetric problems.
At \(p=2\) the bound follows from Parseval's identity, and for
\(0<p<2\) from monotonicity of the power means.

For \(p>2\) a decrease in the second moment may be offset by
greater variation in the chord lengths. Write
\(\E\) for normalized arclength average and
\(r=|\gamma(s+u)-\gamma(s)|/c_L(u)\). At \(p=3\),
\eqref{eq:main} is equivalent to
\begin{equation}\label{eq:fluctuation}
 \E[(2r+1)(r-1)^2]\le3(1-\E r^2).
\end{equation}
Thus the quadratic deficit controls a fluctuation that gives
greater weight to the longer chords. At half the perimeter the
constant three is attained in the limit along nearly circular
ellipses (Section~\ref{sec:sharp}).

At this separation the length
\(d(s)=|\gamma(s+L/2)-\gamma(s)|\) has period \(L/2\), since a
half-period shift interchanges the endpoints. Its first possible
nonconstant Fourier mode has frequency two. Restricting the
period of \(d\) gives a family of sharp inequalities.

\begin{theorem}\label{th:period}
Let \(k\ge2\) be even. Suppose that a closed unit-speed curve of
length \(L\) in \(\R^n\), \(n\ge2\), satisfies \(d(s+L/k)=d(s)\).
Then
\[
 D_p(L/2)\le (L/\pi)^p,\qquad 0<p\le k^2-1,
\]
with equality exactly for a circle traversed once.
For every \(p>k^2-1\) there are smooth strictly convex plane
curves in this class arbitrarily close to a circle for which
the inequality fails.
\end{theorem}

The hypothesis concerns only the length of the antipodal chord.
No symmetry of the curve is assumed. The case \(k=2\) recovers
the unrestricted exponent three at half the perimeter, while
\(k=4\) gives fifteen.

The value \(k^2-1\) appears in the second variation of the
antipodal moment in the \(k\)-th mode of the tangent angle
\cite{AntipodalNotes}. Theorem~\ref{th:period} gives the global
inequality at this exponent. The key observation is that a
nonconstant \(d\) must pass from its minimum to its maximum and
back at least \(k\) times in one circuit.

For two independent uniform arclength points, Abrams et al.\
\cite[Question~5.1]{AbramsEtAl2003} ask which powers of their
distance have maximal mean on the circle. Averaging over the
separation changes the problem. The gain on short arcs offsets
a possible loss on longer arcs, giving the bound for
\(0<p\le3+10^{-4}\) (Corollary~\ref{cor:random}). For
\(p>2\sqrt3\), smooth perturbations of the circle give larger
moments.

\subsection{Sharpness at half the perimeter}\label{sec:sharp}
Exner, Fraas and Harrell
\cite[Theorem~2]{EFH} report a local threshold of
\(5/2\) at \(u=L/2\). In the rearrangement of the second term
of their equation~(6), ordering the two chord endpoints and ordering
the two integration variables in the squared increment give a factor
of four in place of two.\footnote{For a bounded interval \(I\) and
real \(g\in L^1(I)\), the identity in question is
\[
 \int_{I^2}\cos(y-x)\left(\int_x^y g(t)\,dt\right)^2dx\,dy
 =4\!\!\int_{\substack{x<t<t'<y\\x,t,t',y\in I}}
 \cos(y-x)g(t)g(t')\,dx\,dt\,dt'\,dy .
\]
Each interchange preserves the integrand after the square is expanded.
The diagonals have measure zero.}

For the obstruction at half the perimeter it suffices to consider
ellipses. Set \(L=2\pi\) and dilate the ellipse with semiaxes
\(1\pm\varepsilon\) by \(\rho\) to restore its perimeter.
Writing \(C=\cos 2\theta\) and averaging uniformly in the
eccentric parameter \(\theta\), we have
\[
 \rho^{-1}=\E_\theta(1-2\varepsilon C+\varepsilon^2)^{1/2}
 =1+\tfrac14\varepsilon^2+O(\varepsilon^4).
\]
Opposite points are half a perimeter apart. Including the
arclength density gives
\begin{align*}
 \frac{D_p(\pi)}{2^p}
 &=\rho^{p+1}\E_\theta\!\left[
 (1+2\varepsilon C+\varepsilon^2)^{p/2}
 (1-2\varepsilon C+\varepsilon^2)^{1/2}\right]\\
 &=1+\tfrac14p(p-3)\varepsilon^2+O_p(\varepsilon^4).
\end{align*}
Both averages are analytic near zero and even by the shift
\(\theta\mapsto\theta+\pi/2\), and \(\E_\theta C^2=1/2\).
This proves failure for \(p>3\). At \(p=3\) the quadratic
term vanishes, whereas \(1-\E r^2\sim\varepsilon^2/2\).
Consequently
\[
 \frac{\E[(2r+1)(r-1)^2]}{1-\E r^2}
 =3-2\frac{1-\E r^3}{1-\E r^2}\longrightarrow3 .
\]

\subsection{Outline of the proof}
Normalize the length to \(2\pi\) and the chord at separation
\(2a\) by \(2\sin a\). The resulting average of the tangent fixes
the modes \(\pm1\), which trace an ellipse. The constraint of
unit speed couples its eccentricity to the higher modes
(Section~\ref{sec:first-harmonic}). At an interior maximum over
separations, stationarity permits a displacement of the endpoints
that changes the higher multipliers while preserving the modes
\(n=\pm1\) and the supporting linear functional of the cubic moment.

There are two limiting regimes. On short arcs the chord average
approaches the tangent, and we compare it with an average in a
rotating frame (Section~\ref{sec:short-intermediate}). At half the
perimeter every multiplier of odd order is stationary. Here we compare
radial variation with angular travel (Section~\ref{sec:extreme}).
Near this endpoint an extremizer is centrally symmetric. The
midpoint of a short arc then represents half a long chord, giving
a second-order comparison with the antipodal case
(Section~\ref{sec:midpoints}). The displacement argument closes
the remaining interval in Section~\ref{sec:move}.

In Section~\ref{sec:period} we return to the radial comparison of
Section~\ref{sec:comparison} to prove Theorem~\ref{th:period}.
The same radial estimate applies to moments about the arclength
centroid (Section~\ref{sec:centroid}).
Section~\ref{sec:applications} treats independent endpoints,
fractional seminorms and pair potentials.

\section{The first harmonic ellipse}\label{sec:first-harmonic}

In Sections~\ref{sec:first-harmonic}--\ref{sec:move} we set
\(L=2\pi\), identify the plane with \(\mathbb C\), and write
\(T=\gamma'\). All norms use normalized arclength measure.
For \(0<a\le\pi/2\) define
\[
 A_ag(s)=\frac1{2\sin a}\int_{s-a}^{s+a}g(t)\,dt,\qquad
 Y_a=A_aT,\qquad F_T(a)=\E|Y_a|^3 .
\]
Thus \(Y_a(s)=(\gamma(s+a)-\gamma(s-a))/(2\sin a)\), and it
suffices to prove \(F_T(a)\le1\) with rigidity. The multiplier
of \(A_a\) at \(n\ne0\) is \(b_n(a)=\sin(na)/(n\sin a)\).

Write \(c_n=\widehat T(n)=\E[T(s)e^{-ins}]\). By reflection, rotation and a
shift of parameter we may suppose \(c_1=P\ge c_{-1}=m\ge0\).
Both modes are fixed by \(A_a\). Put
\[
 H=Pe^{is}+me^{-is},\qquad c=Pm,\qquad v^2=P^2+m^2,\qquad q=1-v^2.
\]
The ellipse \(H\) has semiaxes \(P+m\) and \(P-m\). If \(c>0\),
then \(|H|^2=v^2+2c\cos 2s\) gives \(\E|H|^3>v^3\) by strict
convexity. This oscillation has to cancel in \(|T|^2\).

Let \(R_0=T-H\), \(E_2=|c_2|^2+|c_{-2}|^2\),
\(E_3=|c_3|^2+|c_{-3}|^2\), and \(W=\sum_{|n|\ge4}|c_n|^2\).
Closure and unit speed give \(c_0=0\) and \(q=E_2+E_3+W\).
At frequency two, \(|T|^2=1\) gives
\begin{equation}\label{eq:autocorrelation}
 c+Pc_3+m\overline{c_{-3}}+\widehat{|R_0|^2}(2)=0.
\end{equation}
The last term pairs indices of the same sign differing by two.
In each pair the larger absolute index is at least four. Two
applications of Cauchy--Schwarz give
\begin{equation}\label{eq:ellipse-tail}
 c\le v\sqrt{E_3}+\sqrt{qW}\le\sqrt{q-E_2}.
\end{equation}
If \(q=0\), then \(c=0\) and \(T\) integrates to a circle traversed once.

For \(|n|\ge2\) we have \(|b_n(a)|<1\), since
\(\sin(na)/\sin a\) for \(n>0\) is a sum of \(n\) unit complex
numbers with successive arguments differing by \(2a\). Thus
\(\E|Y_a|^2=1\) implies \(q=0\).

\subsection{The cubic moment and its first variation}
To include the displacement in Section~\ref{sec:move}, let \(B\)
be any real even Fourier multiplier fixing \(\pm1\) with
\(BT\in L^\infty\). Set
\[
 Z=BT-H,\qquad f=|H|H,\qquad J=2(P+m)+\|BT\|_\infty .
\]
For \(g(z)=|z|^3\), \(\|D^2g(z)\|\le 6|z|\). Integrating Taylor's remainder along
\(H+tZ\) using \(|H+tZ|\le(1-t)|H|+t|BT|\) and \(\|H\|_\infty=P+m\), we obtain
\begin{equation}\label{eq:cubic-taylor}
  \E|BT|^3 \le \E|H|^3+3\operatorname{Re}\E(f\overline Z)+J\|Z\|_2^2.
\end{equation}
Since \(f\) is antiperiodic and \(Z\) has no first harmonic, only odd modes
\(|n|\ge3\) of \(f\) pair with \(Z\). Denote by \(\Pi_{\ge k}\) the orthogonal
projection onto \(|n|\ge k\).

\begin{lemma}\label{lem:first-harmonic}
If \(v>0\), put \(X=4c^2/v^4\) and \(\kappa=8\sqrt2/(3\pi)-19/16\). Then \(0\le X\le1\),
\begin{align}
  \E|H|^3 &\le v^3\left(1+\frac{3}{16}X+\kappa X^2\right), \label{eq:ellipse-cubic}\\
  \|\Pi_{\ge3}f\|_2 &\le \frac c2,\qquad
  \|\Pi_{\ge5}f\|_2 \le \frac{\sqrt6}{8}\frac{c^2}{v^2} \le \frac{\sqrt6}{16}c, \label{eq:ellipse-projections}
\end{align}
and
\begin{equation}\label{eq:ellipse-coefficients}
  P+m\le\frac4\pi,\qquad c^2\le q(1-q/2).
\end{equation}
\end{lemma}

\begin{proof}
Since \(2Pm\le P^2+m^2\), we have \(X\le1\). By homogeneity, take \(v=1\) for
\eqref{eq:ellipse-cubic} and the first bound in \eqref{eq:ellipse-projections}. Set
\(\phi(x)=\E(1+\sqrt x\cos 2s)^{3/2}\) for \(0\le x\le1\), so \(\E|H|^3=\phi(X)\).
Expanding for \(x<1\) gives \(\phi(x)=\sum_{j\ge0}a_jx^j\) with positive
coefficients \(a_j=\binom{3/2}{2j}\E\cos^{2j}(2s)\), \(a_0=1\), and \(a_1=3/16\).
Since \(\phi(1)=8\sqrt2/(3\pi)\), we get \(\sum_{j\ge2}a_j=\kappa\), whence
\(\phi(x)\le1+3x/16+\kappa x^2\), proving \eqref{eq:ellipse-cubic}.

For \(\Pi_{\ge3}f\), put \(x=X\). An orthonormal basis for the first harmonics is
\(H\) and \(K=me^{is}-Pe^{-is}\). With \(\langle g,h\rangle=\E(g\overline h)\), we
have \(\langle f,H\rangle=\phi(x)\) and, by evenness of \(|H|\) and differentiation
of \(\phi(t^2)\),
\[
  \langle f,K\rangle=(m^2-P^2)\E[|H|\cos 2s]=(m^2-P^2)\frac{4\sqrt x}{3}\phi'(x).
\]
Since \((P^2-m^2)^2=1-x\) and \(\|f\|_2^2=\E|H|^4=1+x/2\), the bound
\(\|\Pi_{\ge3}f\|_2^2\le x/16\) reduces to
\(\phi(x)^2+\frac{16}{9}x(1-x)\phi'(x)^2\ge 1+7x/16\). Let
\[
  B_4(x)=1+\frac{3}{16}x+\frac{9}{1024}x^2+\frac{35}{16384}x^3+\frac{3465}{4194304}x^4.
\]
Then \(\phi\ge B_4\) and \(\phi'\ge B_4'\) on \((0,1)\). In
\(D(x)=B_4(x)^2+\frac{16}{9}x(1-x)B_4'(x)^2-1-7x/16\), the constant and linear
coefficients vanish, those of degrees \(2,3,4\) are \(1/512\), \(11/16384\),
\(655/2097152\), and those of degrees \(5\) through \(8\) are nonpositive. Thus
\(D(x)\ge x^4D(1)=x^4\bigl((5030025/4194304)^2-23/16\bigr)>0\) on \((0,1]\).
Continuity at the endpoints and rescaling give \(\|\Pi_{\ge3}f\|_2\le c/2\).

For \(\Pi_{\ge5}f\), write \(r=|H|\) at the original scale. From \(r^2=v^2+2c\cos
2s\), we have \(r=v+(c/v)\cos 2s-(r-v)^2/(2v)\). Multiplying by \(H\), the first
two terms lie in modes \(\pm1,\pm3\), while
\[
  \frac{r(r-v)^2}{2v}=\frac{2c^2}{v}\frac{r}{(r+v)^2}\cos^2 2s \le \frac{c^2}{2v^2}\cos^2 2s.
\]
Taking \(L^2\) norms with \(\E\cos^4 2s=3/8\) and \(2c\le v^2\) yields \eqref{eq:ellipse-projections}.

Finally, \(P+m=|2\E[T(s)\cos s]|\le 2\E|\cos s|=4/\pi\). For any
\(\alpha,\beta\in\mathbb{C}\), \(|P\bar\alpha+m\bar\beta|\le\E|\alpha e^{is}+\beta
e^{-is}|=\E|\alpha+\beta e^{is}|\), so the dual \(H^1\) norm of \((P,m)\) is at
most \(1\). By Kovalev and Yang \cite[Theorem~1.2]{KovalevYang2020},
\(v^4+2c^2=\E|P+me^{is}|^4\le1\). Substituting \(v^2=1-q\) gives \(c^2\le
q(1-q/2)\).
\end{proof}

\subsection{A cubic criterion}
Only odd frequencies enter the linear term of
\eqref{eq:cubic-taylor}. The separate allowance for the second
harmonic in the following criterion will be used to fix its
multiplier on a whole interval in Section~\ref{sec:move}.
All terminating decimals denote rational numbers.
For trigonometric estimates one may use
\(3.1415926<\pi<3.1415927\) and the alternating series on
\([0,\pi/2]\) after range reduction.

\begin{lemma}[Cubic criterion with even modes]\label{lem:cubic-criterion-gen}
Put \(e=\sum_{n\ne0,\ n\ \text{even}}|c_n|^2\), \(o=q-e\).
If \(q>0\), then \(\E|BT|^3<1\) provided
\[
 3\operatorname{Re}\E(f\overline Z)+J\|Z\|_2^2
 \le 0.185c^2+0.445o+0.559E_2+0.495(e-E_2).
\]
\end{lemma}
\begin{proof}
Equation~\eqref{eq:autocorrelation} pairs indices of the same parity.
Write \(s_+=\max(s,0)\). On the odd chains
Cauchy--Schwarz gives \(v\sqrt{E_3}+\sqrt{o(o-E_3)}
\le\sqrt{(1-e)o}\). On the even chains the larger absolute index
is at least four. Thus
\[
 c\le\sqrt{(1-e)o}+\sqrt{e(e-E_2)}.
\]
For \(e>0\) put \(r=\sqrt{1-E_2/e}\). Squaring and rearranging gives
\[
 q-c^2\ge e\left[1-r^2+
  \left(\sqrt{1-e}\,r-\sqrt{q-e}\right)^2\right]
 \ge e\left[1-r^2+(r-\sqrt q)_+^2\right].
\]
Indeed \(\sqrt{1-e}\,r-\sqrt{q-e}\) increases with \(e\) at fixed
\(q,r\). Consequently, for \(q\le Q\),
\[
 0.114 E_2+0.050(e-E_2)\le L(q-c^2)
\]
for each of the pairs
\[
 (Q,L)=(7/40,0.150),\quad(1/5,0.165),\quad(3/10,0.250).
\]
This is immediate for \(e=0\). Otherwise we need
\(0.114-0.064r^2\le L[1-r^2+(r-\sqrt Q)_+^2]\).
Below \(\sqrt Q\) the difference of right and left decreases.
Above \(\sqrt Q\) it is
\(0.064r^2-2L\sqrt Q\,r+L(1+Q)-0.114\).
For the first pair its minimum on the real line exceeds \(0.0007\).
For the other two pairs the vertex lies beyond one and
\(L(1-\sqrt Q)^2>0.050\).

For \(0<q\le3/10\) we have
\[
 (1-v^3)/q=v+(1+v)^{-1}\ge 3/2-2q/5.
\]
Indeed the difference equals \(q(4v^2-2v-1)/(10(1+v)^2)\ge0\).
Since \(4\kappa<0.052\), the coefficient of \(c^2/v\)
in \eqref{eq:ellipse-cubic} is bounded by \(0.75+0.052X\).
Put \(K=c^2/q\).
By \eqref{eq:cubic-taylor} and Lemma~\ref{lem:first-harmonic} it suffices
to show
\[
 (A/\sqrt{1-q}+0.185-L)K+0.445+L+0.4q<1.5,
 \qquad A\ge0.75+0.052X.
\]
For \(q\le7/40\), \(X\le4q(1-q/2)/(1-q)^2<0.939\).
Use \(A=0.799\), \(L=0.150\) and \(K\le1-q/2\) from \eqref{eq:ellipse-coefficients}.
The resulting bound increases since \((1-q/2)/v=(v+1/v)/2\)
increases and the remaining affine term has positive slope.
At \(7/40\) the bound is less than \(1.4997\).

On \([7/40,1/5]\) and \([1/5,3/10]\) use \(A=0.802\),
\(L=0.165,0.250\), respectively. The bound
\(2c=(P+m)^2-v^2\le16/\pi^2-1+q<0.622+q\) gives \(K\le(q+0.622)^2/(4q)\).
Both resulting bounds are convex, since the power series of
\(A/\sqrt{1-q}+0.185-L\) has positive coefficients and the product
has lowest power \(q^{-1}\). At the two endpoints of the first
interval the bounds are below \(1.4995,1.465\), and on the second
they are below \(1.478,1.449\), respectively.

For \(q\ge3/10\) the right side of the hypothesis is at most
\(0.185c^2+0.559q\). Using \(c\le v^2/2\) yields
\[
 \E|BT|^3\le0.559+v^2(1.2005v+0.04625v^2-0.559)
 <0.559+0.7\cdot0.5<1 .
\]
This also covers \(v=0\) directly.
\end{proof}
\section{Short separations}\label{sec:short-intermediate}

Write \(\Delta_j(a)=1-\E|Y_a|^j\). We retain a fraction of
the quadratic deficit for use in Section~\ref{sec:iid}.
More precisely, we prove
\begin{equation}\label{eq:short-margin}
  \Delta_3(a)\ge \frac{1}{125}\Delta_2(a),\qquad
  \Delta_2(a)\ge q\sin^2a \qquad (0<a\le\pi/4).
\end{equation}
For every \(0<a\le\pi/2\), Parseval and \(|Y_a|\le M:=a/\sin a\) give
\begin{equation}\label{eq:short-energy}
 \Delta_2(a)=\sum_{|n|\ge2}(1-b_n^2)|c_n|^2\le q,\qquad
 1-\Delta_3(a)\le M(1-\Delta_2(a)).
\end{equation}
In particular, \(F_T(a)\ge1\) implies
\(\Delta_2(a)\le1-1/M\), a bound we shall use also in
Section~\ref{sec:move}. For now let \(0<a\le\pi/4\) and suppose
that \(\Delta_3(a)<\Delta_2(a)/125\). Then
\[
 \Delta_2(a)<\frac{1-1/M}{1-1/(125M)}
                 \le\frac{125}{124}(1-1/M).
\]
Here and below \(b_n=b_n(a)\). Write
\[
  Q(a)=\frac{1-\sin a/a}{\sin^2a}
      =2\int_0^1\left(\frac{\sin(ta/2)}{\sin a}\right)^2dt.
\]
For \(0<t\le1\), the logarithmic derivative of the ratio inside
the integral is
\[
  a^{-1}[(ta/2)\cot(ta/2)-a\cot a]>0,
\]
since \(x\cot x\)
decreases on \((0,\pi/2]\). Thus \(Q\) is increasing.
Since \(b_n(a)\to1\) for each fixed \(n\) as \(a\to0\),
the tail \(Y_a-H\) need not be small. We use a comparison field
of norm at most one that agrees with the circular tangent.

\subsection{Rotated tangent averages}
For the circular tangent \(T_0(s)=e^{is}\), one has
\(e^{-ih}T_0(s+h)=T_0(s)\). Given a symmetric probability measure
\(\nu\) on \(\R\), define
\[
  U_\nu(s)=\int e^{-ih}T(s+h)\,d\nu(h),\qquad
  v_n=\int\cos((n-1)h)\,d\nu(h).
\]
Then \(|U_\nu|\le1\), and its Fourier coefficient at \(n\) is
\(v_nc_n\). In particular \(v_1=1\).

Put \(C=1+2M>3\). We use the scalar inequality
\[
  2r^3-3r^2+t^2\le C(r-t)^2,
  \qquad 0\le r\le M,\quad 0\le t\le1.
\]
For \(r\ge1\), subtracting the left side from
\((1+2r)(r-t)^2\) gives \(2r(1-t)(2r-t)\ge0\).
For \(r\le1\), the difference with coefficient \(3\) takes its
minimum at \(t=\min(3r/2,1)\). The minimum is
\(r^2(3/2-2r)\) for \(r\le2/3\) and \(2(1-r)^3\) otherwise.
Apply the inequality with \(r=|Y_a|\), \(t=|U_\nu|\), and use
the reverse triangle inequality. Subtracting
\(2=2\sum_n|c_n|^2\) and applying Parseval gives
\begin{equation}\label{eq:rotated-tangent-comparison}
  2(F_T(a)-1)\le \ell m^2-\sum_{|n|\ge2}g_n|c_n|^2,
\end{equation}
where
\[
  \ell=1-v_{-1}^2+C(1-v_{-1})^2,\qquad
  g_n=2-3b_n^2+v_n^2-C(b_n-v_n)^2.
\]
The mode \(n=1\) cancels. To control the contribution \(\ell m^2\)
from \(n=-1\), we bound \(P\) from below and use
\eqref{eq:ellipse-tail} to compare \(m^2\) with the higher-mode
energies weighted by \(g_n\).

\subsection{The cost of the reverse first harmonic}
The largest \(\lambda\) for which
\(\lambda|n-1|\le |n|\) for all \(|n|\ge2\) is \(2/3\), attained
at \(n=-2\). This allows comparison on the first lobe of the sinc function.
Take \(\nu\) uniform on \([-2a/3,2a/3]\), so that
\(v_n=\operatorname{sinc}(2(n-1)a/3)\), where
\(\operatorname{sinc}z=\sin z/z\) and \(\operatorname{sinc}0=1\).
For \(|n|=2\), \(1-b_n^2=\sin^2a\). For \(|n|\ge3\),
\[
  1-b_n^2\ge\tfrac74\sin^2a.
\]
Indeed, for \(|n|a\le\pi\), monotonicity of sinc gives
\(0\le b_n\le b_3=1-4\sin^2a/3\), whence
\(1-b_n^2\ge(16/9)\sin^2a\). For \(|n|a>\pi\), use
\(|b_n|\le M/\pi\le1/(2\sqrt2)\). Thus, without any assumption
on \(\Delta_3\),
\[
 q\sin^2a\le \bigl(q+\tfrac34(q-E_2)\bigr)\sin^2a\le\Delta_2(a).
\]
Under our contradiction hypothesis,
\[
 q+\tfrac34(q-E_2)<\tfrac{125}{124}Q(\pi/4)
 =\tfrac{125}{124}(2-4\sqrt2/\pi)<0.202.
\]
Put \(x=P^2\). By \eqref{eq:ellipse-tail},
\(x(1-x-q)\le q-E_2\), so \(q\ge x(1-x)/(1+x)\). Hence
\[
  0.202>q+\frac34(q-E_2)
  \ge(1-3x/4)q+\frac34x(1-x)
  \ge\frac74\frac{x(1-x)}{1+x}.
\]
The last function is concave and exceeds \(0.202\) at both \(0.399\)
and \(7/10\). Since \(x\ge(1-q)/2>0.399\), we obtain \(x>7/10\).

\subsection{The multiplier bounds}
We claim that
\[
  g_n\ge0.32(1-b_n^2)\quad(|n|\ge2),\qquad g_{\pm3}>5\ell/2,\qquad
  g_n>3\ell/5\quad(|n|\ge4).
\]
Here \(M<1.111\), \(C<3.223\), and
\(1-v_{-1}\le8a^2/27\) gives \(\ell<0.715a^2<0.45\).
First let \(z=|n|a\le\pi\), \(|n|\ge2\), and put \(b=b_n\).
Since \(2|n-1|a/3\le z\), we have \(b/M\le v_n\le1\).
The quadratic defining \(g_n\) is concave in \(v_n\). At \(b/M\)
its value is
\[
  2(1-b^2)-b^2[1-M^{-2}+C(1-M^{-1})^2]
  \ge \tfrac32(1-b^2).
\]
Indeed, \(1-M^{-1}\le a^2/6\), the bracket is less than
\(0.39a^2\), and \(1-b^2\ge\sin^2a>0.81a^2\).
At \(v_n=1\) the value is
\((1-b^2)[3-C(1-b)/(1+b)]\).
For \(b\ge1/3\), both endpoint values exceed \(1.38(1-b^2)\).
This includes \(|n|=3\), where
\(1-b_3^2\ge(16/9)\sin^2a\).
For \(1/5\le b\le1/3\), both values exceed \(0.6\).
For \(b<1/5\), we have \(z>5/2\) since \(\sinc(5/2)>1/5\),
and \(|n|\ge4\).
Thus \(2|n-1|a/3\ge z/2>5/4\) and \(0\le v_n<0.8\).
Separate concavity in \(b,v_n\) gives \(g_n>0.57\) by testing
the corners of \([0,0.2]\times[0,0.8]\).

For \(z\ge\pi\) we have \(|b_n|<0.28\), since
\(|\operatorname{sinc} z|\le1/4\) by \(|\sin z|\le z-\pi\)
up to \(4\) and \(|\sin z|\le1\) thereafter.
Here \(|n|\ge4\), so \(y=2|n-1|a/3\ge z/2\).
If \(y\ge\pi\) then \(|v_n|\le1/4\).
Otherwise \(z\le2\pi\) and \(\sinc y\le\sinc(z/2)\), so
\[
 z(|b_n|+|v_n|)\le-1.111\sin z+2\sin(z/2)\le0.70z .
\]
Indeed the middle expression is concave on \([\pi,2\pi]\),
and its tangent at \(7\pi/6\) is below \(0.70z\) at both ends.
Thus in either case, with \(B=|b_n|\),
\[
 g_n\ge 2-3B^2+(0.70-B)^2-3.223(0.70)^2>0.32.
\]
Here the worst sign is opposite to \(b_n\), and the resulting
expression decreases with \(|v_n|\) and then with \(B\).
These estimates give all three bounds. For \(b\ge1/3\) use
\(1.38\cdot0.81>3(0.715)/5\) and
\(1.38\cdot(16/9)\cdot0.81>5(0.715)/2\).

Finally, \eqref{eq:autocorrelation}
gives \(Pm\le P|c_3|+m|c_{-3}|+\sqrt{qW}\).
Weighted Cauchy--Schwarz yields
\[
  m^2\le
  \left(\tfrac52E_3+\tfrac35W\right)
  \left(\tfrac25+\frac{2m^2}{5x}+\frac{5q}{3x}\right).
\]
With \(m^2=1-x-q\), the second factor is at most
\[
 \frac25+\frac{(2/5)\cdot0.3+(19/15)\cdot0.202}{0.7}<0.94 .
\]
Hence \(\ell m^2\le0.94\sum_{|n|\ge2}g_n|c_n|^2\).
By \eqref{eq:rotated-tangent-comparison},
\[
 2\Delta_3(a)\ge 0.06\sum_{|n|\ge2}g_n|c_n|^2
 \ge 0.06\cdot0.32\,\Delta_2(a).
\]
Since \(0.06\cdot0.32>2/125\), this contradicts our assumption
and proves \eqref{eq:short-margin}. In particular \(F_T(a)<1\)
for \(q>0\) throughout this range.

\section{Extremizers and antipodal chords}\label{sec:extreme}

\subsection{Existence and first variation}
For each \(0<a\le\pi/2\), maximize \(F_T(a)\) over the relaxed class
\[
 \mathcal T=\{T\in L^\infty(\R/2\pi\Z;\R^2): |T|\le1,\ \E T=0\}.
\]
The primitives with \(\gamma(0)=0\) form a compact set in the uniform
topology by Arzel\`a--Ascoli. Uniform convergence preserves the
chord moment, so a maximizer exists.

Every maximizer has unit speed almost everywhere. Otherwise there
is a set of positive measure on which \(|T|\le1-\eta\) for some
\(\eta>0\). Intersect it with an arc of length less than
\(\min(2a,2\pi-2a)\) so that the intersection has positive measure.
Choose a nonzero bounded mean-zero field \(V\) supported there.
If \(A_aV=0\), differentiation gives \(V(s+2a)=V(s)\) almost
everywhere, contrary to the disjointness of the supporting arc and
its translate. Strict convexity of the cube of the norm now gives
\[
 F_T(a)<\tfrac12(F_{T+\varepsilon V}(a)+F_{T-\varepsilon V}(a))
\]
for small \(\varepsilon>0\), a contradiction.

By Reshetnyak majorization \cite[Definition~9.53 and Theorem~9.56]{AKP},
there is a planar convex boundary \(C\) of the same perimeter with
\[
 |\gamma(s)-\gamma(t)|\le |C(s)-C(t)|
\]
in corresponding arclength parametrizations. We allow a segment
traversed in both directions as a degenerate boundary. A maximizer
can therefore be chosen convex, and it remains maximal with respect
to variations in the full class \(\mathcal T\).

Write \(g(X)=|X|X\) and \(\mathcal U=A_a g(Y_a)\).
For a maximizer \(T\), differentiation along the segment from
\(T\) to \(V\in\mathcal T\) and self-adjointness of \(A_a\) give
\begin{equation}\label{eq:variation}
 \E[\mathcal U\cdot(V-T)]\le0 .
\end{equation}
We call a field antiperiodic if translation by \(\pi\) reverses
its sign. If \(T\) is antiperiodic, so is \(\mathcal U\).
When \(\mathcal U\) never vanishes we may then take
\(V=\mathcal U/|\mathcal U|\). The integrand is nonnegative,
so \(T=\mathcal U/|\mathcal U|\) almost everywhere.

\subsection{A radial comparison}\label{sec:comparison}
At \(a=\pi/2\) we have
\(Y_{\pi/2}(s-\pi/2)=G(s)=(\gamma(s)-\gamma(s+\pi))/2\). Thus \(G\)
is antiperiodic, \(|G'|\le1\) and \(|G|\) has period \(\pi\).
We give the comparison for a general radial period, as it will
also be used in the proof of Theorem~\ref{th:period}.

Let \(G:\R/2\pi\Z\to\R^n\) be absolutely continuous with
\(\E G=0\), \(|G'|\le1\), and \(r=|G|\) of period \(2\pi/k\),
\(k\ge2\) an integer. Write \(b=\min r\), \(R=\max r\).
If \(b>0\), write \(G=r\omega\). Then \(\E|\omega'|\ge1\).
Indeed, a spherical loop of length less than \(2\pi\) splits into
two arcs of equal length less than \(\pi\) with common endpoints
\(A,B\). For every point \(P\) on either arc its spherical
distances \(\alpha,\beta\) to the endpoints satisfy
\(\alpha+\beta<\pi\), so \(P\cdot(A+B)=\cos\alpha+\cos\beta>0\).
This contradicts \(\E G=0\).

Suppose \(b<R\). For \(p>0\) set
\[
 C=\frac{R^{p+1}-b^{p+1}}{R-b},\quad H_p(t)=t(C-t^p),\quad
 \ell=H_p(b)=H_p(R).
\]
Thus \(H_p\ge\ell\) on \([b,R]\), and its maximum is
\(M_p=px^{p+1}\) at \(x=(C/(p+1))^{1/p}\).
The equal endpoint values allow a constant coefficient for angular
travel while the radial coefficient vanishes at both positive
turning radii. By \((r')^2+r^2|\omega'|^2\le1\),
\[
 C-r^p\ge\sqrt{H_p(r)^2-\ell^2}\,\frac{|r'|}{r}+\ell|\omega'|.
\]
If \(b=0\), then \(\ell=0\) and we omit the angular term.
The coefficient of \(|r'|\) is then \(C-r^p\), with value
\(C=R^p\) at \(r=0\). Starting at a minimum, the radius travels in each period from
\(b\) to \(R\) and back. Applying the chain rule to a
primitive of this coefficient on the two passages gives
\begin{equation}\label{eq:radial-action}
 C-\E r^p\ge\ell+\frac{k}{\pi} I_p,\qquad
 I_p=\int_b^R\sqrt{H_p(t)^2-\ell^2}\,\frac{dt}{t}.
\end{equation}

Let \(t_-<t_+\) be the positive roots of \(H_p(t)=M_p y\),
\(0<y<1\), and put \(w_p(y)=\log(t_+/t_-)\),
\(w_0(y)=\operatorname{arcosh}(1/y)\). Layer integration gives
\begin{align}
 I_p&=\int_\ell^{M_p}w_p(u/M_p)\frac{u\,du}{\sqrt{u^2-\ell^2}},
 \label{eq:levels}\\
 \int_\ell^{M_p}w_0(u/M_p)\frac{u\,du}{\sqrt{u^2-\ell^2}}
 &=\frac{\pi}{2}(M_p-\ell).\label{eq:reference-width}
\end{align}
For the first identity integrate \(u/\sqrt{u^2-\ell^2}\) up to
\(H_p(t)\) and interchange the integrals. For the second use
\(w_0(u/M_p)=\int_u^{M_p}(t^2-u^2)^{-1/2}\,dt\) and
\(\int_\ell^t u\,du/\sqrt{(u^2-\ell^2)(t^2-u^2)}=\pi/2\).
Tonelli's theorem includes \(\ell=0\). Since
\(C-M_p=(p+1)x^p-px^{p+1}\le1\), it follows that
\begin{equation}\label{eq:width-test}
 w_p(y)>\frac2k w_0(y)\quad(0<y<1)
 \quad\Longrightarrow\quad \E r^p<1 \quad(b<R).
\end{equation}

\subsection{The cubic deficit}
At \(p=3\), \(k=2\) we retain the excess width to control the
extreme radii in Section~\ref{sec:midpoints}.

\begin{lemma}\label{lem:radial}
Let \(G\) be an absolutely continuous antiperiodic plane curve
with \(|G'|\le1\) almost everywhere. Then \(\E|G|^3\le1\), with
equality only for a unit circle centered at zero traversed once at
unit speed. For \(b=\min |G|\), \(R=\max |G|>0\), put
\[
 z=b/R,\quad x=R\left(\frac{(1+z)(1+z^2)}4\right)^{1/3},
 \qquad \Lambda=\frac{z(1+z+z^2)}3
 \left(\frac4{(1+z)(1+z^2)}\right)^{4/3}.
\]
Then
\begin{equation}\label{eq:radial}
 1-\E|G|^3\ge (x-1)^2(3x^2+2x+1)
       +\frac{x^4}{128}(1-\Lambda^2)^2 .
\end{equation}
\end{lemma}
\begin{proof}
If \(r\) is constant, Wirtinger's inequality gives
\(r^2\le\E|G'|^2\le1\), with equality only in the first harmonics.
At unit radius these parametrize the stated circle. For \(R>0\)
we have \(x=R,\ \Lambda=1\) in this case and the difference in
\eqref{eq:radial} is \(3R^3(1-R)\).

Suppose \(b<R\). In Section~\ref{sec:comparison} take \(p=3\),
\(k=2\), so that \(C=(b+R)(b^2+R^2)=4x^3\), \(M_3=3x^4\)
and \(\ell/M_3=\Lambda\). Put
\(\eta=t_-/t_+\), \(j=((1-\eta)/(1+\eta))^2\),
\(S=y\cosh w_3(y)\), and \(T_0=\sqrt{1-y^2}\).
Substitution of \(C=t_+^3(1+\eta)(1+\eta^2)\) gives
\[
 S^3-1=\frac{j^2(9+j)}{27(1+j)},\qquad
 y=S\frac{1-j}{1+j}.
\]
In particular \(S\ge1\), \(T_0\le2\sqrt j/(1+j)\) and
\(1+S+S^2\le3(1+j)^2\), the last bound following from \(S\le1+j\).
Convexity of the hyperbolic cosine therefore gives
\[
 w_3-w_0\ge\frac{S-1}{\sqrt{S^2-y^2}}
 \ge\frac{j^{3/2}}{18S(1+j)^2}
 \ge\frac{T_0^3}{144}.
\]
Here \(\sqrt{S^2-y^2}=2S\sqrt j/(1+j)\).
In \eqref{eq:levels} put \(s=\sqrt{u^2-\ell^2}/M_3\).
With \(A=\sqrt{1-\Lambda^2}\), \eqref{eq:reference-width} gives
\[
 I_3-\tfrac\pi2(M_3-\ell)
 \ge\frac{M_3}{144}\int_0^A(A^2-s^2)^{3/2}\,ds
 =\frac{\pi M_3}{768}A^4 .
\]
Now use \eqref{eq:radial-action} and
\(1-C+M_3=(x-1)^2(3x^2+2x+1)\).
This proves \eqref{eq:radial} and strictness when \(b<R\).
\end{proof}

Applying the lemma to the half-difference above gives
\(F_T(\pi/2)\le1\). In the equality case \(|Y_{\pi/2}|=1\),
so quadratic equality in Section~\ref{sec:first-harmonic} gives \(q=0\).

\subsection{Symmetry of maximizers}
The half-period window annihilates the even modes. Near this
separation we can increase their contribution by reversing the even
part of the tangent on selected arcs, preserving the speed pointwise.

\begin{lemma}\label{lem:symmetry}
If \(0<d=\pi/2-a\le1/9\), every maximizing tangent is antiperiodic.
\end{lemma}
\begin{proof}
Decompose \(T=O+B\) into its odd and even Fourier modes, so that
\(O=(T-T(\cdot+\pi))/2\). Then \(\E B=0\) and
\(4O\cdot B=|T|^2-|T(\cdot+\pi)|^2=0\).

Write \(X=A_aO,\ Y=A_aB,\ r=|X|\), and let
\(\mu=\max_{|n|=1}\int_0^\pi |B\cdot n|\).
On any subinterval of a period the integral of \(B\) has norm
at most \(\mu/2\), by projection and complementation.
Averaging directions gives \(\int_0^\pi|B|\le\pi\mu/2\).
The complement of a window has length \(2d\). Consequently
\[
 \|Y\|_\infty\le\frac{\mu}{4\cos d},\quad
 \E|Y|\le\frac{d\mu}{2\cos d},\quad
 F_T(a)\le\E r^3+3M\E|Y|^2,\qquad M=a/\sin a.
\]
The last inequality follows by pairing shifts by \(\pi\) and
bounding the Hessian on the ball of radius \(M\).

Suppose \(\mu>0\). Choose a maximizing direction \(n\), put
\(f_0=|B\cdot n|\), and set \(\tau(s)=\int_0^s f_0\).
In the coordinate \(\tau\), each half-period has length \(\mu\)
and the projected mass is uniform. Let \(\sigma\) alternate between \(1\) and \(-1\) on successive
half-open intervals of length \(\mu\), with phase uniform on
\([0,2\mu)\). Use \(\operatorname{sgn}(0)=1\).
As \(\tau(s+\pi)=\tau(s)+\mu\),
\[
 V=O+\eta B,\qquad
 \eta(s)=\sigma(\tau(s))\operatorname{sgn}(B(s)\cdot n)
\]
is antiperiodic and has unit norm. Each window has \(f_0\)-mass
\(\mu-k\), where \(0\le k\le\mu\) and \(\E k=2d\mu/\pi\).
The projection of its integral of \(\eta B\) onto \(n\) equals
\(\int_{\tau(s-a)}^{\tau(s+a)}\sigma(t)\,dt\).
With probability \((\mu-k)/\mu\) this interval crosses a jump,
in which case the integral is uniform on
\([-(\mu-k),\mu-k]\). Otherwise its square is \((\mu-k)^2\).
Pairing opposite phases and using the tangent line to \(t^{3/2}\)
at \(r^2\) now gives
\[
 \E_\sigma F_V(a)\ge\E r^3+
 \frac3{8\cos^2d}\E\left[r\left(\frac{\mu^2}3-k^2+
                              \frac{2k^3}{3\mu}\right)\right].
\]
Since \(k^2-2k^3/(3\mu)\le3\mu k/8\), comparison with the upper
bound for \(F_T(a)\) gives a strict improvement provided
\begin{equation}\label{eq:sym-test}
 \E r>(3+9/(4\pi))Md .
\end{equation}

To check this, the even multipliers satisfy \(|b_{2j}|\le\sin d\)
for \(j\ne0\), by \(|\sin(2jd)|\le |j|\sin(2d)\).
Hence \(\E r^3\ge1-3M\sin^2 d>0.94\).
Put \(m_r=\E r\), \(b_r=\min r\), \(R_r=\max r\).
The function \(r\) is \(\pi\)-periodic and \(K\)-Lipschitz with
\(K=1/\cos d\). Integrating \(r(R_r^2-r^2)\) over the two
passages between the extrema gives
\[
 R_r^2 m_r-\E r^3\ge
 \frac{2}{\pi K}\int_{b_r}^{R_r} t(R_r^2-t^2)\,dt
 =\frac{(R_r^2-b_r^2)^2}{2\pi K}.
\]
Completing the square in \(R_r^2-b_r^2\) and using \(b_r\le m_r\)
yields \(\E r^3\le m_r^3+(\pi K/2)m_r^2\). Thus \(m_r>0.62\).
The right side of \eqref{eq:sym-test} is less than \(0.62\), since
\(Md=d(\pi/2-d)/\cos d\) increases up to \(d=1/9\). This
contradicts maximality and proves \(B=0\) almost everywhere.
\end{proof}

\section{Midpoints near half the perimeter}\label{sec:midpoints}
Let \(0<d=\pi/2-a\le1/9\). We first show that a convex
maximizer satisfies \(q<1/50\). In this range antiperiodicity
alone suffices for the comparison with the half-period.

\subsection{A geometric estimate for the midpoint}
By Lemma~\ref{lem:symmetry} we may center the convex maximizer so
that \(G(s+\pi)=-G(s)\). Orient it counterclockwise and set
\[
 W_t(s)=\tfrac12(G(s+t)+G(s-t)),\qquad N(t)=\E|W_t|^3 .
\]
The endpoints of the chord centered at \(s-\pi/2\) are
\(G(s-d)\) and \(-G(s+d)\). Thus \(Y_a(s-\pi/2)=W_d(s)/\cos d\).
See Figure~\ref{fig:midpoint}. Maximality gives \(N(d)\ge\cos^3d\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.02,every node/.style={font=\small}]
\coordinate (O) at (0,0);
\coordinate (A) at ({3.1*cos(19)},{1.32*sin(19)});
\coordinate (C) at ({3.1*cos(69)},{1.32*sin(69)});
\coordinate (B) at ($(O)!-1!(C)$);
\coordinate (W) at ($(A)!.5!(C)$);
\draw[semithick] (O) ellipse (3.1 and 1.32);
\draw[very thick] (A) arc[start angle=19,end angle=69,x radius=3.1,y radius=1.32];
\draw[densely dashed] (B)--(C);
\draw[thin] (A)--(C);
\draw[thick,->] (B)--(A);
\draw[thick,->] (O)--(W);
\foreach \p in {O,A,B,C,W} \fill (\p) circle (1.35pt);
\node[above left] at (O) {\(O\)};
\node[right] at (A) {\(A\)};
\node[below] at (B) {\(B\)};
\node[above] at (C) {\(-B\)};
\node[below right] at (W) {\(W_d\)};
\end{tikzpicture}
\caption{Reflect \(B\) through the center \(O\). The midpoint of
\(A\) and \(-B\) is \(W_d=(A-B)/2\). The heavy arc has length \(2d\) (schematic).}
\label{fig:midpoint}
\end{figure}

A doubled segment is excluded. In that case \(N(0)=\pi^3/32\), whereas
\(N(0)\ge N(d)\ge\cos^3(1/9)>\pi^3/32\) by convexity.
Use \(b,R,z,x,\Lambda\) from Lemma~\ref{lem:radial}. Since the
origin lies in the interior, \(b>0\), and \(2R\le\pi\) by the
distance between antipodes. Let \(\nu(\theta)\) be the outward
unit normal and \(h(\theta)\)
the support function. Write \(\langle\cdot\rangle\) for the uniform
average in \(\theta\), and \(G(u)\) for a support point with normal
\(\nu(\theta)\). Such a point is unique for almost every angle.
The perimeter formula gives \(\langle h\rangle=1\). The extrema of
\(h\) are \(b,R\), so \(b\le1\le R\), and
\(|G(u)|^2=h^2+(h')^2\) almost everywhere. The variation of \(h^2\)
in one period of length \(\pi\) is at least \(2(R^2-b^2)\).
Taking the norm of the average of \((h^2,h|h'|)\) gives
\begin{equation}\label{eq:support-deficit}
 D:=\langle |G(u)|h\rangle-1
 \ge\sqrt{1+R^4(1-z^2)^2/\pi^2}-1 .
\end{equation}

The coefficient \(D\) also occurs in
\(N(t)=N(0)-\tfrac32(1+D)t^2+o(t^2)\).
With \(g(X)=|X|X\), differentiation and integration in the turn
measure of the tangent give
\begin{equation}\label{eq:turn}
 -\frac{N'(t)}{3t}
 =\left\langle\frac1{2t}\int_{-t}^t
       \nu(\theta)\cdot g(W_t(u+y))\,dy\right\rangle .
\end{equation}
Indeed \(2\partial_t W_t(s)=T(s+t)-T(s-t)\), and the latter
difference is the integral of \(-\nu\,d\theta\) over the intervening
arc. At a corner \(u\) stays fixed as \(\theta\) runs through the
normal interval. Integrating first in \(s\) gives \eqref{eq:turn}
by Fubini. These identities hold almost everywhere in \(t\),
which suffices since \(N\) is Lipschitz. The right side of
\eqref{eq:turn} tends to \(1+D\) as \(t\downarrow0\).

For \(|y|\le t\) the distance from \(W_t(u+y)\) to \(G(u)\) is at
most \(t\). On the joining segment central symmetry gives
\(|\nu\cdot X|\le h\), so
\[
 |\nabla(\nu\cdot g)(X)|=\sqrt{|X|^2+3(\nu\cdot X)^2}\le R+h .
\]
Integrating \eqref{eq:turn} yields
\(N(d)\le N(0)-3(1+D)d^2/2+(R+1)d^3\).
Put \(\delta=x^4(1-\Lambda^2)^2/128\). Using
\(\cos^3d\ge1-3d^2/2\) and \eqref{eq:radial}, we obtain
\begin{equation}\label{eq:rough}
 1-N(0)\le(R+1)d^3,\qquad
 D+\frac{2\delta}{3d^2}\le\tfrac23(R+1)d .
\end{equation}

\subsection{The curvature bound and a second comparison}
The error in \eqref{eq:rough} can be reduced by comparing each
midpoint first with the tangent line. To justify that comparison
we derive a curvature bound from maximality. Define
\[
 I(s)=\int_{s-a}^{s+a} g(W_d(v+\pi/2))\,dv .
\]
This is a positive multiple of \(\mathcal U\) in
\eqref{eq:variation}, and \(|I'|\le2R^2\).
First integrate \(g(G)\) over the full half-boundary from \(s\)
to \(s+\pi\). Project onto the inward normal to its diameter,
pointing into the selected half. In polar coordinates based on that
diameter, \(ds\ge |G|\,d\varphi\), so the projection is at least
\(b^3\int_0^\pi\sin\varphi\,d\varphi=2b^3\).
Removing an arc of length \(d\) at each end costs at most \(Rd^2\),
since the distance to the diameter is bounded by the arclength
from the nearer endpoint.
Moreover
\[
 W_d-G=\tfrac12(d-|\cdot|)_+*dT,\qquad
 \int_0^{2\pi}|W_d-G|\,ds\le\pi d^2 ,
\]
where \(dT\) is the distributional derivative of the tangent
and convolution is unnormalized. The total variation of \(dT\) is at most \(2\pi\), since a tangent
jump contributes the chord of the corresponding arc of directions.
The identity follows by integration by parts and the bound by
the mass \(d^2\) of the triangular kernel. Since \(|W_d-G|\) is \(\pi\)-periodic
and \(\|Dg\|\le2R\) on the ball of radius \(R\),
\[
 |I|\ge 2b^3-(1+\pi)Rd^2 .
\]
When this lower bound is positive, \eqref{eq:variation} gives
\(T=I/|I|\). The tangent is then Lipschitz. Its curvature
\(\kappa=|T'|\) satisfies
\[
 \kappa\le K:=\frac{2R^2}{2b^3-(1+\pi)Rd^2},
 \qquad \E\kappa^2\le K ,
\]
because the total turn is \(2\pi\).

Set \(L_*=\sqrt{(R+d)^2+3R^2}\) and
\(c_*=b^3/(R^2+d^2)^{3/2}\).
On the tangent line at \(G(u)\) the function
\(\nu\cdot g(G(u)+yT(u))=h|G(u)+yT(u)|\)
has second derivative \(h^3/|G(u)+yT(u)|^3\).
Averaging this derivative at \(y\) and \(-y\) gives at least \(c_*\)
by convexity of \(x^{-3/2}\). Thus the average of the function
over \([-t,t]\) is at least \(h|G(u)|+c_*t^2/6\).

To return to the midpoint, write
\[
 |G(u+w)-G(u)-wT(u)|
 \le\int_0^{|w|}(|w|-r)\kappa(u+\operatorname{sgn}(w)r)\,dr .
\]
In the normal-angle average \(d\theta=\kappa(u)\,du\), each product
of curvatures has arclength mean at most \(K\) by Cauchy--Schwarz.
The two displacements \(w=y\pm t\) therefore give a mean error
bounded by \(K[(y+t)^2+(y-t)^2]/4\). Its average in \(y\) is
\(2Kt^2/3\). On the joining segment the gradient is bounded by \(L_*\).
Substituting in \eqref{eq:turn} and integrating gives
\[
 N(d)\le N(0)-\tfrac32(1+D)d^2+
                  (L_*K/2-c_*/8)d^4 .
\]
Together with
\(\cos^3d\ge1-3d^2/2+7d^4/8-61d^6/240\),
obtained from \((3\cos d+\cos3d)/4\), this yields
\begin{equation}\label{eq:fine}
 D+\frac{2\delta}{3d^2}
 \le d^2\left(\frac{L_*K}{3}-\frac7{12}
            +\frac{61d^2}{360}-\frac{c_*}{12}\right).
\end{equation}

\subsection{From the radii to the Fourier energy}
If \(b=R\) the curve is a circle. Suppose \(b<R\).
The secant of \(t^{3/2}\) on \([b^2,R^2]\) has slope
\(k=(R^2+Rb+b^2)/(R+b)\). Put \(j=bR/(R+b)\).
Since \(G\) is antiperiodic, all modes of its tangent outside
\(\pm1\) have order at least three, so \(\E|G|^2\le1-8q/9\).
Evaluating the secant at one gives
\[
 N(0)\le1+(1-b)(R-1)(1+j)-8kq/9 .
\]
Use \((1-zR)(R-1)\le(1-z)^2/(4z)\), \(R\ge1\) and
\eqref{eq:rough} to conclude
\begin{equation}\label{eq:secant}
 q\le\frac98\left[
 \frac{(1-z)^2}{4z}\frac{1+2z}{1+z+z^2}
 +(1+\pi/2)d^3\frac{1+z}{1+z+z^2}\right].
\end{equation}
\paragraph{The radius ratio.}
By \eqref{eq:secant} it suffices to prove \(z>0.79\).
Put \(t=1-z\), \(\delta=x^4(1-\Lambda^2)^2/128\) and
\(A=D+2\delta/(3d^2)\).
Equations \eqref{eq:rough} and \eqref{eq:fine} give
\[
 A<0.1905,\qquad
 (81A+0.58)(z^3-2.072/(81R^2))\le0.686,
\]
with the second estimate asserted only when the last factor is
positive. In that case \(2b^3-(1+\pi)Rd^2>0\), as required for
\eqref{eq:fine}.
For the second inequality use \(7/12-61/(360\cdot81)>0.58\),
\((1+\pi)/2<2.072\), \(D\ge0\) and \(L_*/(3R)\le\sqrt{(10/9)^2+3}/3<0.686\).
The radial deficit \eqref{eq:radial} gives \(x>0.975\), since
\(1-4x^3+3x^4\) decreases up to one and at \(0.975\) exceeds
\((1+\pi/2)/729\ge1-N(0)\).
Thus
\[
 R\ge r(z)=0.975\left(\frac4{(1+z)(1+z^2)}\right)^{1/3}.
\]
As \(z\) increases, \(r(z)\) decreases and \(\Lambda\) increases
by the formula in \(p\) below. If \(z\le0.414\), monotonicity gives \(R>1.308\) and
\(\Lambda<0.709\), hence \(D>0.097\) and \(\delta>0.00174\),
contrary to \(A<0.1905\).

Suppose now \(0.414\le z\le0.79\), so \(0.21\le t\le0.586\)
and \(R>1.084\). We retain the growth of both radial penalties
as the radii separate. With \(s=t-0.21\), we claim
\[
 81 A\ge e^{0.46s}(18t^2+44.8t^4).
\]
Rationalizing \eqref{eq:support-deficit} gives
\[
 \frac D{t^2}\ge B(z):=
 \frac{r(z)^4(1+z)^2}{(22/7)^2(2+0.3t^2)} .
\]
Indeed the square root with \(R,\pi\) replaced by \(r(z),22/7\)
is at most \(1+0.3t^2\), since
\(r(z)^4(1+z)^2/(22/7)^2<0.6\) by monotonicity.
The logarithm of \(B\) is concave, as follows from
\[
 \log B=\mathrm{const}+\tfrac23\log(1+z)
 -\tfrac43\log(1+z^2)-\log(2+0.3t^2).
\]
At \(z=0.414,0.79\) the values of \(B\) exceed
\(0.281,0.2228\), respectively. Thus \(81B\ge18e^{0.46s}\).

For the other penalty set \(p=(1-z)/(1+z)=t/(2-t)\).
The identity \(\Lambda=(1-p^2)(1+p^2/3)/(1+p^2)^{4/3}\)
and \((1+h)^{8/3}\ge1+8h/3+20h^2/9\) at \(h=p^2<0.18\)
give
\[
 \frac{1-\Lambda^2}{t^2}\ge H(p):=
 \frac{(1+p)^2(1+p^2/2)}{(1+p^2)^3}.
\]
Indeed, subtracting \((1-h)^2(1+h/3)^2\) from the quadratic
lower bound leaves at least \(4h+2h^2\), and
\((1+h)^{8/3}\le(1+h)^3\). The logarithm of \(H\) is concave,
since \((\log H)''\le1-6(1-p^2)/(1+p^2)^2<0\).
At \(p_0=0.21/1.79\) and \(p_1=0.586/1.414\), the values of
\(H\) exceed \(1.206,1.350\), respectively.
Since \(1.206e^{0.37(p_1-p_0)}<1.350\) and
\(p-p_0\ge2s/(1.79)^2\), we get \(H^2\ge1.206^2e^{0.46s}\).
This proves the claim, since \(81^2(0.975)^4(1.206)^2/192>44.8\).

It follows from \(e^{-0.46s}\ge1-0.46s\) and the second midpoint
estimate that
\[
 e^{0.46s}P(t)(z^3-0.022)\le0.686,\qquad
 P(t)=0.58-0.27s+18t^2+44.8t^4 .
\]
The product is log-concave. Indeed \(P\) increases from a value
above \(1.46\), and \(P''P-(P')^2\) decreases from a value below
\(7.2\). To see the latter write \(P=C-Lt+at^2+bt^4\).
The derivative is
\(2aL+(24bC-4a^2)t-12bLt^2-8abt^3-24b^2t^5<0\).
Hence \((\log P)''<4\), whereas
\((\log(z^3-0.022))''\le-3/z^2<-4\).
The product exceeds \(0.688\) at both endpoints, a contradiction.
The right side of \eqref{eq:secant} decreases in \(z\) for
\(z\ge0.79\). Evaluation at \(z=0.79\), \(d=1/9\) yields
\(q<0.0198<1/50\).

\subsection{Direct comparison with the half-period}
Midpoint averaging contracts the circle by the factor \(\cos d\).
After division by this factor the first harmonics are fixed and
\(b_3(\pi/2-d)-b_3(\pi/2)=4\sin^2d/3\).
To retain this second-order change we estimate the difference
of the two moments before estimating either remainder.

\begin{lemma}\label{lem:direct-half-sharp}
Let \(T\) be an antiperiodic unit tangent. For \(0<d\le1/9\),
\(a=\pi/2-d\) and \(0<q\le1/50\), we have
\[
 1-F_T(a)\ge \tfrac16 d^2q .
\]
\end{lemma}
\begin{proof}
Write \(Y=A_aT\), \(Y_*=A_{\pi/2}T\), \(\Delta=Y_*-Y\),
\(g(z)=|z|z\), \(E=e^{is}\) and \(\sigma=\sqrt q<0.1415\).
Antiperiodicity identifies \(Y\) with a rescaled midpoint,
\[
 Y(s)=\frac{Y_*(s+d)+Y_*(s-d)}{2\cos d},\qquad
 F_T(\pi/2)-F_T(a)\ge3\operatorname{Re}\E(g(Y)\overline\Delta)
\]
by convexity. On odd modes set \(b_n^*=\sin(n\pi/2)/n\),
\(b_n=b_n^*\cos(nd)/\cos d\) and \(\delta_n=b_n^*-b_n\).
The first harmonics cancel. Factoring the difference of cosines gives
\[
 |\delta_n|\le\frac{n^2-1}{2|n|\cos d}d^2\le0.504|n|d^2,\qquad
 |\E(V\overline\Delta)|\le0.504d^2\sigma\|V'\|_2
\]
for every periodic \(H^1\) field \(V\), by Parseval.

\emph{Concentration in the third mode.}
Suppose \(F_T(a)>1-d^2q/6\).
Since \(P^2+m^2=1-q\), \(Pm\le\sigma\) and \(P\ge m\),
we have \(P>0.979\), \(m\le1.022\sigma\).
For \(Z=Y-H\), we have \(0.316<-b_3\le1/3\) and
\(|b_n|\le1/(|n|\cos d)<0.202\) for \(|n|\ge5\). Thus
\[
 \|Z\|_2\le\sigma/3,\quad
 \|Z\|_\infty\le \frac{\sqrt{\pi^2/4-2}}{\cos d}\sigma
 <0.69\sigma<0.098,\qquad \|Z'\|_2\le\sigma/\cos d .
\]
Use the pointwise Taylor bound with remainder
\((3|H|+|Z|)|Z|^2\), obtained by integrating the Hessian along
the segment. Since \(|H|\le v+(c/v)\cos 2s\) and \(c/v<0.143\),
the cosine term vanishes on the third modes alone. Indeed, for the projection \(Z_3\) onto \(\pm3\),
\(\E(\cos 2s\,|Z_3|^2)=0\). With \(X_3=\sqrt{E_3}/3\),
\(X_5=0.202\sqrt W\), the mean remainder is at most
\[
 3.098(X_3^2+X_5^2)+0.429(2X_3X_5+X_5^2)
 \le0.345E_3+0.144W+0.058\sqrt{E_3W}\le0.350q.
\]
The last step uses \(0.058\sqrt{E_3W}\le0.005E_3+0.169W\).
Since \(4c^2/v^4<0.084\), \eqref{eq:ellipse-cubic} gives
\(\E|H|^3\le v^3+0.763c^2\). Using \eqref{eq:ellipse-projections}
and \(\|Z\|_2\le\sigma/3\) in the linear term, we obtain
\[
 1-0.0021q<F_T(a)
 \le v^3+0.763c^2+\tfrac12 c\sigma+0.350q .
\]
As \((1-v^3)/q>1.4924\), this implies \(c>0.937\sigma\).
Writing \(\alpha=|c_3|/\sigma\), the frequency-two identity yields
\[
 -P\operatorname{Re}c_3\ge c-m|c_{-3}|-\sigma\sqrt W
 >(0.937-0.203\sqrt{1-\alpha^2})\sigma .
\]
Here \(\sqrt{m^2+q}<0.203\). Since \(x+0.203\sqrt{1-x^2}\)
increases on \([0,0.82]\) and is below \(0.937\)
there, \(\alpha>0.82\) and hence \(-P\operatorname{Re}c_3>0.82\sigma\).

\emph{Signed midpoint estimate.}
Write \(U=Y-PE=m\overline E+Z\) and
\[
 g(Y)=P^2E+\tfrac32 PU+\tfrac12 PE^2\overline U+N .
\]
In the real pairing with \(\Delta\), the two linear terms at mode
three contribute
\[
 \tfrac32 Pb_3\delta_3|c_3|^2+\tfrac12 c\delta_3\operatorname{Re}c_3
 >0.923d^2q,
\]
since \(-\delta_3=4\sin^2d/3>1.327d^2\).
Both contributions have the same sign. The diagonal one comes
from the decrease of \(|b_3|\), and the other from the negative
real part of \(c_3\) forced by the unit-speed condition.
On the remaining odd indices \(I=\mathbb Z_{\mathrm{odd}}\setminus
\{1,-1,3\}\), keep the sign of the diagonal term. We have
\[
 b_n\delta_n=
 \frac{\cos(nd)(\cos d-\cos(nd))}{n^2\cos^2 d}
 \ge-0.323d^2.
\]
Indeed if \(\cos(nd)<0\), put \(x=|n|d\). Then
\(-\cos x\le x-\pi/2\) and \(2(x-\pi/2)\le x^2/\pi\).
If \(\cos(nd)>\cos d\), use \(1-\cos d\le d^2/2\).
The reflection \(n\mapsto2-n\) preserves \(I\), with
\(|n|/|2-n|\le5/3\). Thus
\(|\delta_n b_{2-n}|\le0.504d^2(5/3)/\cos d\) there.
Cauchy--Schwarz bounds the loss on \(I\) by
\[
 \left(\tfrac32\,0.323+\frac{0.504}{2\cos d}\frac53\right)
 d^2\sum_{n\in I}|c_n|^2 < 0.299d^2q .
\]

\emph{Tangential remainder.}
The triangle inequality and orthogonality give
\[
 \|U\|_\infty<1.712\sigma,\qquad
 \|U'\|_2^2=m^2+\|Z'\|_2^2<(1.435\sigma)^2,\qquad
 \|U\|_2<1.076\sigma .
\]
Thus \(|Y|\ge P-\|U\|_\infty>0.73\). Since \(U\in H^1\), the
chain rule gives \(N\in H^1\) and, with \(B=PE\) and
\(L=Dg(B+U)-Dg(B)\),
\[
 N'=LU'+LB'-D^2g(B)[U,B'] .
\]
The derivative \(Dg\) is \(2\)-Lipschitz. Indeed, for a unit vector
\(p\) and \(\lambda=p\cdot z/|z|\), direct differentiation gives
\(|D^2g(z)[p,p]|^2=1+6\lambda^2-3\lambda^4\le4\).
Polarization and continuity of \(Dg\) at zero give the claim.
The remaining terms vanish to second order in \(U\). In coordinates with \(B=(P,0)\),
\(B'=(0,P)\), \(Y=(x,y)\), \(r=|Y|\), direct substitution gives
\[
 LB'-D^2g(B)[U,B']=P(r-x)(-y/r,2+x/r).
\]
Its norm is at most \(3P(r-x)\le\tfrac32|U|^2\), since
\(|U|^2=(r-P)^2+2P(r-x)\). Consequently
\[
 \|N'\|_2\le\|U\|_\infty\left(2\|U'\|_2+\tfrac32\|U\|_2\right).
\]
Thus the loss from \(N\) is at most
\[
 0.504d^2\sigma\|N'\|_2<0.549d^2q.
\]
It follows that
\[
 F_T(\pi/2)-F_T(a)>3(0.923-0.299-0.549)d^2q>\tfrac16 d^2q,
\]
contrary to the half-period bound and our assumption.
\end{proof}

We can now exclude a noncircular convex maximizer for
\(0<d\le1/9\). Its tangent is antiperiodic by
Lemma~\ref{lem:symmetry}. A constant radius would give a circle. Otherwise
\eqref{eq:secant} and the radius comparison give
\(q<1/50\), while noncircularity gives \(q>0\).
Lemma~\ref{lem:direct-half-sharp} would then give \(F_T(a)<1\),
contradicting maximality.

\section{Moving the chord endpoints}\label{sec:move}
\subsection{Reduction to a stationary separation}
Consider \(S(a)=\max_{T\in\mathcal T} F_T(a)\) on \([\pi/4,\pi/2]\).
The windows are uniformly Lipschitz in \(a\) on this interval, so
\(S\) is continuous. The circle gives \(S\ge1\), and
Sections~\ref{sec:short-intermediate} and \ref{sec:extreme} give
\(S(\pi/4)=S(\pi/2)=1\) with rigidity.

If \(S>1\) somewhere, choose an interior maximum and a convex
maximizer there. If \(S\equiv1\) and a noncircular loop attains
equality in the interior, majorize it at that separation. A circular
majorant would give \(|Y_a|\le1\) everywhere on the original curve.
Cubic equality would force quadratic equality and hence \(q=0\),
a contradiction. Thus either failure of the desired conclusion
produces a noncircular convex maximizer \(T\) at an interior
maximum of \(F_T\). Section~\ref{sec:midpoints} excludes
\(0<\pi/2-a\le1/9\).

Keep this \(T\) fixed. Write \(z=\cos a\), \(d=\pi/2-a\) and
\(V=(T(s+a)+T(s-a))/2\). Continuity of translations in \(L^2\)
gives \(\sin a\,\partial_aY_a=V-zY_a\) in \(L^2\).
Since the windows are uniformly bounded, stationarity gives
\(\E[g(Y_a)\cdot\partial_aY_a]=0\) with \(g(X)=|X|X\).
The supporting plane inequality for \(|X|^3\) at \(Y_a\) yields,
for every real \(t\),
\begin{equation}\label{eq:move}
  1\le F_T(a)\le\E|C_tT|^3,\qquad
  C_tT=Y_a-t\sin a\,\partial_aY_a=(1+tz)Y_a-tV.
\end{equation}
The multipliers \(d_n=(1+tz)b_n-t\cos(na)\) fix \(\pm1\).
It suffices to choose one \(t\) for which the right side of
\eqref{eq:move} is strictly less than one. We reduce the third
multiplier on the first interval and prescribe the second on the
other.

In the next two subsections \(B=C_t\) in \eqref{eq:cubic-taylor}
and \(q>0\) by noncircularity.

\subsection{A signed displacement}
Suppose first that \(\pi/4\le a\le2\pi/5\).
On the third harmonic \(d_3=b_3+\tfrac83 tz(1-z^2)\).
As \(b_3\) changes sign at \(a=\pi/3\), we reverse the displacement
there by taking
\[
 t=-\tfrac34 b_3=\tfrac14-z^2
   =\tfrac14\left((2\sin a)^2-3\right),\qquad
 d_3=b_3[1-2z(1-z^2)].
\]

\paragraph{Multiplier bounds.}
Here \(0.309<z\le1/\sqrt2\) and \(M=a/\sin a<1.322\).
The original multipliers satisfy \(|b_n|\le z\) for \(|n|\ge2\).
Use the formulas for \(b_2,b_3,b_4\) and
\(1/(5\sin a)\le\sqrt2/5\) thereafter.
Hence \(F_T(a)\ge1\) implies \(q\le Q(2\pi/5)<0.27\)
by \eqref{eq:short-energy}. We claim
\[
 J=2(P+m)+\|C_tT\|_\infty<4.1,\qquad
 |d_2|<0.5822,\quad |d_3|<0.1,\quad |d_n|<0.35\quad (|n|\ge4).
\]
Indeed \(tz=z/4-z^3<0.049\). For \(t\ge0\),
\(\|C_tT\|_\infty\le1.049M+0.155\).
For \(t<0\) it is at most \(M+|t|(1-z)\le M+1/8\),
since \(z\ge1/2\) and \(|t|\le1/4\).
Both give the stated bound using \(P+m\le4/\pi\).
Next \(d_2=z+t(1-z^2)\) increases since
\(1-5z/2+4z^3>0\), and its maximum is \(1/\sqrt2-1/8\).
In the expression for \(d_3\), the factor \(1-2z+2z^3\)
is positive and convex. On \(z\le1/2\) it is bounded by
\(0.442\) and \(|b_3|<0.207\). On \(z\ge1/2\) it is bounded
by \(1-1/\sqrt2\) and \(b_3\le1/3\).
For \(x=z-1/2\), \(|x|<0.208\), we have
\[
 d_4=-\tfrac14+\tfrac18 x-\tfrac{11}8 x^2+
       x^4(14+18x+6x^2),
\]
which lies between \(-0.34\) and zero.
Finally \(1+tz\le1.2(1-0.59z^2)\le1.2\sin a\).
For the first inequality the difference is convex on this interval
and its tangent at \(z=0.6\) is positive. The second follows from
the secant bound for \(\sqrt{1-y}\) on \([0,1/2]\).
By Cauchy--Schwarz,
\begin{equation}\label{eq:envelope}
 d_n^2\le t^2+\left(\frac{1+tz}{n\sin a}\right)^2.
\end{equation}
For \(|n|\ge5\) this gives \(d_n^2\le1/16+(1.2/5)^2<0.35^2\).

\paragraph{The cubic estimate.}
Let \(X=\sqrt{E_3}\), \(W_0=\sqrt W\) and \(h=\sqrt q\).
Since \(c\le vX+hW_0\), the first harmonic estimates and the
Taylor bound give
\begin{align*}
 \E|C_tT|^3-v^3
 &\le 4.1(0.5822)^2E_2+\frac{0.802}{v}(vX+hW_0)^2\\
 &\quad +(vX+hW_0)(0.15X+0.161W_0)
       +4.1(0.01X^2+0.35^2W_0^2).
\end{align*}
Here the linear pairing uses
\(\|\Pi_{\ge3} f\|_2\le c/2\) and
\(\|\Pi_{\ge5} f\|_2\le\sqrt6\,c/16\).
Bounding \(2XW_0\le X^2+W_0^2\), the coefficient on \(X^2\) is
\[
 1.0325v+0.877h+0.041<1.38,
\]
since the expression increases up to \(h=\sqrt{0.27}\) on the
range in question. The coefficient on \(W_0^2\) is at most
\[
 0.802h^2/v+1.038h+0.0805+4.1(0.35)^2<1.38.
\]
The coefficient on \(E_2\) is below \(1.39\), whereas
\((1-v^3)/q=v+(1+v)^{-1}>1.39\). Thus \(\E|C_tT|^3<1\), contrary to \eqref{eq:move}.

\subsection{Fixing the second multiplier}
As \(a\) approaches \(\pi/2\), the coefficient of \(t\) in \(d_3\)
tends to zero. A larger displacement would also affect the whole
tail. We set \(d_2=e_0=9/25\), so that
\[
 t=\frac{e_0-z}{1-z^2},\qquad
 d_3=\frac{-1+8e_0z-4z^2}{3},\qquad
 d_4=-e_0+z^2(6e_0-4z).
\]
On \(2\pi/5\le a\le\pi/2-1/9\) we have
\(0.11088<\sin(1/9)\le z\le\cos(2\pi/5)=(\sqrt5-1)/4\).
Both \(t\) and \(M=a/\sin a\) decrease with \(z\), giving
\(0.0563<t<0.2523\) and \(M<1.469\).
Maximizing \(z(e_0-z)/(1-z^2)\) on \([0,e_0]\) gives \(tz = z(e_0-z)/(1-z^2)\le
(1-\sqrt{1-e_0^2})/2 < 0.0336\).
Moreover, the derivative numerator of \((e_0-z)(1+1.469z)/(1-z^2)\) is the
quadratic \((-1+1.469e_0)+2(e_0-1.469)z+(-1+1.469e_0)z^2\), whose coefficients are
negative.
Therefore
\[
  \|C_t T\|_\infty \le M + t(1+Mz) \le 1.469 + \frac{(0.36-0.11088)(1+1.469\cdot 0.11088)}{1-0.11088^2} < 1.7624,
\]
so \(J = 2(P+m)+\|C_t T\|_\infty \le 8/\pi + 1.7624 < 4.309\).

\paragraph{Even modes.} We have \(d_2=0.36\) and \(-0.36<d_4<0\).
For even \(n\ge6\), \eqref{eq:envelope} and \(\sin a=\cos d>0.948\) give
\[
  |d_n|^2 \le t^2 + \left(\frac{1+tz}{n\sin a}\right)^2
  < 0.2523^2 + \left(\frac{1.0336}{6\cdot 0.948}\right)^2 < 0.313^2 < 0.36^2.
\]
Since \(z^2(6e_0-4z)\) increases for \(0<z<e_0\),
\[
 |d_4|\le 0.36-0.11088^2(2.16-4\cdot0.11088)<0.3389.
\]
Denote the even and odd parts of \(Z\) by \(Z_{\mathrm{even}}\)
and \(Z_{\mathrm{odd}}\), respectively. With \(e,o\) as in
Lemma~\ref{lem:cubic-criterion-gen}, we have \(J(0.36)^2<0.559\) and \(J(0.3389)^2<0.495\), giving
\[
 J\|Z_{\mathrm{even}}\|_2^2\le0.559 E_2+0.495(e-E_2).
\]

\paragraph{Odd modes.} The function \(|d_3| = (1-8e_0 z+4z^2)/3\) decreases on
\(z\le e_0\), so at \(z>0.11088\) we obtain \(|d_3|<0.2433=:j\).
Up to sign, every odd multiplier with \(n\ge 5\) equals \(\frac{1+t\sin d}{n\cos d}\cos(nd)-t\sin(nd)\).
Whenever \(nd\le\pi/2\), both trigonometric factors are nonnegative, so \(|d_n|\le
\max\bigl(\frac{1+tz}{5\cos d},\, t\bigr)<0.2523\).
Since \(d\le\pi/10\), this covers \(n=5\). For \(n=7,9,11\) with
\(nd>\pi/2\), we have \(z>\sin(\pi/(2n))\), so \(t\) is below
\(0.145,0.193,0.223\), respectively. Then \eqref{eq:envelope}
gives \(|d_n|<0.245\).
For \(n\ge13\) use \(|d_n|^2\le t^2+C/(1-z^2)\), where \(C=(1.0336/13)^2\).
The derivative of this bound is
\(2[Cz-t(1-2e_0z+z^2)]/(1-z^2)^2<0\),
since \(Cz<0.003\) and \(t(1-e_0^2)>0.04\).
At \(z=0.11088\) the bound is less than
\(0.2523^2+C/(1-0.11088^2)<0.2648^2\).
Thus \(|d_n|<0.2648=:k\) for all odd \(n\ge 5\).

\paragraph{Completion of the square.}
Put \(K_o=0.445\) and \(A(b)=b^2/(K_o-Jb^2)\).
On a group of modes with multiplier bound \(b\le k=0.2648\),
let \(F,X\) be the corresponding projection norms of \(f,T\).
Since \(Jk^2<K_o\),
\[
 3bFX-(K_o-Jb^2)X^2\le\tfrac94 A(b)F^2.
\]
Applying this separately to \(|n|=3\) and the remaining odd
modes, and using \(A(k)>A(j)\), we obtain from
\eqref{eq:ellipse-projections}
\begin{align*}
 3\operatorname{Re}\E(f\overline Z)+J\|Z_{\mathrm{odd}}\|_2^2-K_o o
 &\le\tfrac94\left[A(j)\|\Pi_{\ge3} f\|_2^2+
 (A(k)-A(j))\|\Pi_{\ge5} f\|_2^2\right]\\
 &\le\tfrac9{512}\bigl(29A(j)+3A(k)\bigr)c^2
 \le0.1848c^2.
\end{align*}
Adding the even contribution and applying
Lemma~\ref{lem:cubic-criterion-gen} gives \(\E|C_tT|^3<1\),
contrary to \eqref{eq:move}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
All possible interior maxima have been excluded. Thus \(F_T(a)\le1\)
with equality only for a circle traversed once. For \(0<p<3\),
\(\E|Y_a|^p\le F_T(a)^{p/3}\), and the circle has \(|Y_a|=1\).
Rescaling gives \eqref{eq:main}. Section~\ref{sec:sharp} supplies
the counterexamples for larger exponents.
\end{proof}

\subsection{Space curves}
\begin{corollary}\label{cor:space}
Theorem~\ref{th:main} holds in \(\R^n\) for every \(n\ge2\).
Equality at any one admissible pair \((p,u)\) characterizes a circle
in an affine two-plane, traversed once.
\end{corollary}
\begin{proof}
Apply Reshetnyak majorization \cite[Theorem~9.56]{AKP} and then
Theorem~\ref{th:main} to the planar majorant. Equality forces the
majorant to be a circle. Each original chord at that separation
then has length at most \(c_L(u)\), so equality of the means forces
equality of the lengths almost everywhere. At length \(2\pi\) this
gives \(\E|A_aT|^2=\E|T|^2=1\). By coordinatewise Parseval and the
strict multiplier bound in Section~\ref{sec:first-harmonic},
\(T(s)=v\cos s+w\sin s\) for real vectors \(v,w\).
The unit-speed condition gives \(|v|=|w|=1\) and \(v\cdot w=0\).
Integration proves the equality statement. The ellipses in
Section~\ref{sec:sharp} embed in every \(\R^n\).
\end{proof}

\section{Antipodal chords and radial moments}\label{sec:period}
For the antipodal chord, the radial comparison in
Section~\ref{sec:comparison} records how often the radius travels
between its extreme values. A shorter period forces more such
excursions. The period \(L/k\) of
\(d(s)=|\gamma(s+L/2)-\gamma(s)|\) need not be minimal.
If \(k\ge3\) is odd, the periods
\(L/k\) and \(L/2\) imply period \(L/(2k)\), so the even case
applies with \(2k\).

\subsection{The first admissible frequency}\label{sec:first-variation-period}
Set \(L=2\pi\). For any integer \(k\ge2\) let \(f\) be smooth,
of period \(2\pi/k\)
and mean zero. Write \(\langle\cdot\rangle\) for the average in
the polar angle \(\theta\). Consider the polar graph of
\(r=1+\varepsilon f\), dilated by a factor \(\rho\) to restore
the perimeter. Its arclength density before dilation is
\[
 \sigma=\sqrt{r^2+(r')^2}
 =1+\varepsilon f+\tfrac12\varepsilon^2(f')^2+O_f(|\varepsilon|^3),
 \qquad \rho=1/\langle\sigma\rangle .
\]
The \(k\) sectors have equal arclength. For even \(k\),
the endpoints of a half-period chord are opposite and the rescaled
curve has the required period for \(d\). In this case
\[
 \frac{D_p(\pi)}{2^p}
 =\rho^{p+1}\langle r^p\sigma\rangle
 =1+\frac{p\varepsilon^2}{2}
 \bigl((p+1)\langle f^2\rangle-\langle(f')^2\rangle\bigr)
 +O_{p,f}(|\varepsilon|^3).
\]
For all \(k\ge2\), rotational symmetry places the arclength
centroid at zero. Thus \(\rho^{p+1}\langle r^p\sigma\rangle\)
is the centroid moment and has the same expansion also for odd \(k\).
Wirtinger's inequality gives
\(\langle(f')^2\rangle\ge k^2\langle f^2\rangle\).
For \(f=\cos(k\theta)\) the quadratic coefficient is
\(p(p+1-k^2)/4\). This proves sharpness, since strict convexity
persists for small \(\varepsilon\). For the local analysis of
centrally symmetric radial moments see also
\cite[Proposition~5.6]{DKL}. At the critical exponent this
variation has zero quadratic term.

\subsection{A radial inequality}
The width comparison of Section~\ref{sec:comparison} yields
the matching global bound.

\begin{proposition}\label{prop:radius-period}
Let \(G:\R/2\pi\Z\to\R^n\) be absolutely continuous with
\(\E G=0\) and \(|G'|\le1\) almost everywhere. If \(|G|\)
has period \(2\pi/k\) for an integer \(k\ge2\), then
\(\E|G|^p\le1\) for \(0<p\le k^2-1\). Equality holds exactly
for a unit circle centered at zero traversed once at unit speed.
\end{proposition}

\begin{proof}
It suffices to take \(p=k^2-1\). For constant \(r=|G|\),
Wirtinger's inequality gives \(r^2\le\E|G'|^2\le1\).
Equality leaves only the first harmonics, which at constant
unit radius parametrize the asserted circle.

For \(b<R\) use the notation of Section~\ref{sec:comparison}.
In logarithmic coordinates about the maximum of \(H_p\),
\[
 \frac{H_p(xe^t)}{M_p}
 =\frac{(p+1)e^t-e^{(p+1)t}}p
 =1-\frac{p+1}{2}t^2+O_p(|t|^3).
\]
Hence \(w_p(y)\sim2\sqrt{2(1-y)/(p+1)}\) as \(y\uparrow1\).
The ratio \(w_p(y)/w_0(y)\) tends to \(2/\sqrt{p+1}=2/k\),
the coefficient in \eqref{eq:width-test}. We prove
\begin{equation}\label{eq:period-width}
 w_p(y)>\frac2k\operatorname{arcosh}(1/y)\qquad(0<y<1).
\end{equation}
For \(k=2\) this was proved in Lemma~\ref{lem:radial}.

Let \(k\ge3\), \(Q=k^2=p+1\), \(a=w_p(y)/2\) and
\(t_\pm=v e^{\pm a}\). The equations \(H_p(t_\pm)=M_p y\) give
\[
 C=v^p\frac{\sinh(Qa)}{\sinh a},\qquad
 M_p y=v^Q\frac{\sinh(pa)}{\sinh a}.
\]
With \(F(z)=\log(\sinh z/z)\), elimination of \(v\) yields
\[
 -\log y=F(Qa)-F(pa)+\frac{F(Qa)-F(a)}p .
\]
The two terms are \(a\) times the averages of \(F'\) on
\([pa,Qa]\) and \([a,Qa]\), respectively. We use
\begin{equation}\label{eq:period-derivative}
 f(z):=F'(z)=\coth z-1/z\ \text{ is concave},\qquad
 f(z)\le z/\sqrt{9+z^2}\quad(z>0).
\end{equation}
The mean of the two midpoints is \(3Qa/4\). Jensen's inequality,
followed by \eqref{eq:period-derivative}, gives, with \(h=ka\),
\[
 -\log y\le2a f(3Qa/4)
 \le\frac{h^2}{2\sqrt{1+k^2h^2/16}}
 \le\sqrt{1+h^2}-1<\log\cosh h .
\]
For the penultimate step use \(k^2\ge9\) and
\(2\sqrt{1+k^2h^2/16}\ge2\sqrt{1+h^2/2}\ge1+\sqrt{1+h^2}\).
The last step follows by integration from
\(\tanh h>h/\sqrt{1+h^2}\), equivalent to \(\sinh h>h\).
Thus \(y\cosh(kw_p(y)/2)>1\), proving \eqref{eq:period-width}.
The strict inequality for nonconstant radius follows from
\eqref{eq:width-test}.

To verify \eqref{eq:period-derivative}, note that
\(f''(z)=2\cosh z/\sinh^3z-2/z^3<0\). Indeed,
\(3F(z)-\log\cosh z\) vanishes at zero by continuity and its
derivative has the sign of
\(z(3+2\sinh^2z)-3\sinh z\cosh z\). This expression vanishes
at zero and has derivative \(4\sinh z(z\cosh z-\sinh z)>0\).
For \(A=\sqrt{9+z^2}\) and \(g=z/A\), direct differentiation gives
\[
 f'=1-f^2-2f/z,\qquad
 g'-(1-g^2-2g/z)=\frac{(2A-3)(A-3)}{A^3}\ge0 .
\]
Hence \((g-f)'+(g+f+2/z)(g-f)\ge0\). Multiplying by
\(z^2\exp(\int_0^z(g+f))\) and integrating from zero yields
\(g\ge f\), as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:period}]
With \(L=2\pi\), set \(G(s)=(\gamma(s)-\gamma(s+\pi))/2\).
Then \(\E G=0\), \(|G'|\le1\) and \(2|G|=d\).
Proposition~\ref{prop:radius-period} gives the inequality.
At equality \(|G'|=1\) almost everywhere, so the two unit
tangents must be opposite. Hence \(\gamma'=G'\), and
\(\gamma\) is a translate of the circle. The perturbations in
Section~\ref{sec:first-variation-period} prove sharpness.
\end{proof}

\paragraph{Rotational symmetry.}
For example, suppose that a plane curve satisfies
\(\gamma(s+L/m)=R\gamma(s)\), where \(R\) is rotation through
\(2\pi/m\) about a fixed point and \(m\ge2\) is an integer.
The periods \(L/m\) and \(L/2\) of \(d\) give the period \(L/k\)
with \(k=\operatorname{lcm}(m,2)\). Thus the sharp exponent is
\(m^2-1\) for even \(m\) and \(4m^2-1\) for odd \(m\).
Indeed the \(k\)-fold perturbations in
Section~\ref{sec:first-variation-period} have the required
\(m\)-fold symmetry.

\subsection{Distance to the arclength centroid}\label{sec:centroid}
Let \(\bar\gamma=L^{-1}\int_0^L\gamma(s)\,ds\).
Taking \(G=\gamma-\bar\gamma\) in Proposition~\ref{prop:radius-period}
after rescaling to length \(2\pi\) gives the sharp centroid
bound through \(k^2-1\) whenever the distance to the centroid
has period \(L/k\) in the original parametrization. This holds for odd as well as even \(k\) by the
polar examples of Section~\ref{sec:first-variation-period}.

Without a period assumption on \(|\gamma-\bar\gamma|\) one can
still obtain a superquadratic bound. The following
special cases of the conjecture of Dietze, Kachmar and
Lotoreichik~\cite[Conjecture~1.4]{DKL} follow from the half-period
bound in the symmetric case and a Fourier comparison in general.

\begin{corollary}\label{cor:center}
For every closed unit-speed curve of length \(L\) in \(\R^n\),
\(n\ge2\), and \(0<p\le12/5\),
\[
 \frac1L\int_0^L|\gamma(s)-\bar\gamma|^p\,ds
 \le\left(\frac{L}{2\pi}\right)^p .
\]
If \(\gamma(s+L/2)=2x_0-\gamma(s)\) for a fixed \(x_0\), the
bound holds for \(0<p\le3\), and this range is sharp in that class.
In both statements equality characterizes a circle traversed once.
\end{corollary}
\begin{proof}
In the symmetric case integration gives \(x_0=\bar\gamma\).
Apply Corollary~\ref{cor:space} to
\(2|\gamma(s)-\bar\gamma|=|\gamma(s+L/2)-\gamma(s)|\).
The same ellipses as in Section~\ref{sec:sharp} show sharpness.

On a circle of length \(2\pi\), the centered position is the
tangent a quarter-turn earlier. Normalize \(L=2\pi\) and write
\(X=\gamma-\bar\gamma\), \(r=|X|\), \(T=\gamma'\).
As \(\widehat X(k)=\widehat T(k)/(ik)\) for \(k\ne0\), we have
\begin{align*}
 V:=\E(r-1)^2
 &\le\E|X(s)-T(s-\pi/2)|^2\\
 &=\sum_{k\ne0}\left(1+k^{-2}-2\frac{\sin(k\pi/2)}{k}\right)
                        |\widehat T(k)|^2
 \le2(1-\E r^2)=:2D .
\end{align*}
Indeed each coefficient is at most \(2(1-k^{-2})\), by direct
inspection at \(|k|=1,2\) and \(2/|k|+3/k^2\le1\) thereafter.
Also \(r(s)\le\E_t|\gamma(s)-\gamma(t)|\le\pi/2\) by averaging
the shorter arclength.

Put \(p_0=12/5\). On \(0\le x\le\pi/2\) the continuous extension of
\[
 \frac{x^{p_0}-1-p_0(x-1)}{(x-1)^2}
 =p_0(p_0-1)\int_0^1(1-t)(1+t(x-1))^{p_0-2}\,dt
\]
is increasing. At \(11/7>\pi/2\) it is less than \(3p_0/4\),
which is equivalent to \(11^{12}<49\cdot145^5\).
Using \(2\E(r-1)=-D-V\), we conclude
\[
 \E r^{p_0}\le 1-\tfrac12p_0D+\tfrac14p_0V\le1 .
\]
Equality requires \(r=1\) almost everywhere, hence \(D=0\).
Only the first harmonics remain, giving the circle as in
Corollary~\ref{cor:space}. The smaller powers follow by the
power-mean inequality.
\end{proof}

\section{Applications}\label{sec:applications}
\subsection{Two independent points}\label{sec:iid}
Let \(S,S'\) be independent uniform arclength parameters and put
\(\randommoment_p(\gamma)=\E|\gamma(S)-\gamma(S')|^p\).
Since \(S'-S\) modulo \(L\) is uniform and independent of \(S\),
\[
 \randommoment_p(\gamma)=\frac2L\int_0^{L/2}D_p(u)\,du .
\]
Integration of Corollary~\ref{cor:space} gives the circular
bound up to \(p=3\). The gain on short arcs in
\eqref{eq:short-margin} allows a small increase in the exponent.

\begin{corollary}\label{cor:random}
For a closed unit-speed curve of length \(L\) in \(\R^n\), \(n\ge2\),
and \(0<p\le3+10^{-4}\),
\[
 \randommoment_p(\gamma)\le\left(\frac L\pi\right)^p
 \frac{\Gamma((p+1)/2)}{\sqrt\pi\,\Gamma(1+p/2)},\qquad
 \randommoment_3(\gamma)\le\frac{4L^3}{3\pi^4}.
\]
Equality holds precisely for circles traversed once.
For every \(p>2\sqrt3\), there are smooth strictly convex plane
curves arbitrarily close to the circle of the same length with
strictly larger \(\randommoment_p\).
\end{corollary}
\begin{proof}
We keep a weight in the proof for use in
Sections~\ref{sec:energies} and~\ref{sec:potentials}.
For \(0<p\le3+10^{-4}\) and every nonincreasing \(w\ge0\)
with \(0<\int_0^{L/2}u^pw(u)\,du<\infty\), we claim
\begin{equation}\label{eq:weighted}
 \int_0^{L/2}w(u)D_p(u)\,du
 \le\int_0^{L/2}w(u)c_L(u)^p\,du ,
\end{equation}
with equality exactly for circles traversed once.
By Corollary~\ref{cor:space} it remains to consider
\(p=3+\delta\) with \(0<\delta\le10^{-4}\).
First take \(n=2\) and scale to \(L=2\pi\), changing the
argument of \(w\) accordingly. Put
\(r=|Y_a|\), \(\Delta_j=1-\E r^j\), so
\(0\le r\le\pi/2\). Keeping the cubic deficit in \eqref{eq:fluctuation} gives
\(\E[(2r+1)(r-1)^2]=3\Delta_2-2\Delta_3\). Since
\((r+1)^2\le\tfrac53(2r+1)\) on this interval,
\[
 \Delta_4=2\Delta_2-\E[(r+1)^2(r-1)^2]
 \ge\tfrac{10}3\Delta_3-3\Delta_2 .
\]
Convexity of
\(j\mapsto r^j\) for \(j>0\) and Theorem~\ref{th:main} now give
\[
 \Delta_p\ge(1-\delta)\Delta_3+\delta\Delta_4
            \ge\Delta_3-3\delta\Delta_2 .
\]
It remains to compare the integrated quadratic deficit with its
short-arc contribution.

Put \(h(a)=w(2a)\sin^p a\) and
\(A=\int_0^{\pi/4} h(a)\Delta_2(a)\,da\).
By \eqref{eq:short-margin}, \eqref{eq:short-energy} and monotonicity,
\begin{align*}
 A&\ge q w(\pi/2)\int_0^{\pi/4}\sin^{5+\delta}a\,da
       \ge \tfrac1{40}q w(\pi/2),\\
 \int_{\pi/4}^{\pi/2}h(a)\Delta_2(a)\,da
 &\le q w(\pi/2)\int_{\pi/4}^{\pi/2}\sin^3a\,da
       \le\tfrac35 q w(\pi/2)\le24 A .
\end{align*}
Indeed, the two integrals at \(\delta=0\) are
\(8/15-43/(60\sqrt2)\) and \(5\sqrt2/12\), respectively, and
\(x^5(1-x^\delta)\le-\delta x^5\log x\le\delta\) for \(0<x\le1\).
If \(w(\pi/2)=0\), then \(h\) vanishes on \([\pi/4,\pi/2]\).
Using \eqref{eq:short-margin} on the first interval and
\(\Delta_3\ge0\) on the second, we obtain
\[
 \int_0^{\pi/2}h(a)\Delta_p(a)\,da
 \ge(1/125-75\delta)A\ge A/2000 .
\]
Multiplication by \(2^{p+1}\) gives the difference between the
right and left sides of \eqref{eq:weighted}. If \(q>0\), then
\(A>0\) since \(w\) is positive on an initial interval.

In higher dimensions take a planar majorant as in
Corollary~\ref{cor:space}. Equality forces the majorant to be a
circle. At almost every separation of positive weight the original
chords must then have the circular length almost everywhere.
One such separation suffices for quadratic equality, and hence
for rigidity by Corollary~\ref{cor:space}.

Taking \(w=1\) in \eqref{eq:weighted} gives
\[
 \randommoment_p(\gamma)\le
 \left(\frac L\pi\right)^p\frac2\pi\int_0^{\pi/2}\sin^p t\,dt .
\]
The substitution \(x=\sin^2t\) gives the stated constant.

To see how averaging changes the second variation, let \(L=2\pi\)
and prescribe the tangent
\(T_\varepsilon(s)=\exp(is+i\varepsilon\cos2s)\).
Antiperiodicity ensures closure. For \(|\varepsilon|<1/2\)
the tangent angle increases strictly through one turn, so the
primitive \(\gamma_\varepsilon\) is smooth and strictly convex.
For \(0<t\le\pi/2\) put \(b=b_3(t)=1-\tfrac43\sin^2t\). Then
\[
 e^{-is}A_tT_\varepsilon=1+\varepsilon V+\varepsilon^2W+O(|\varepsilon|^3),
 \qquad V=\tfrac i2(be^{2is}+e^{-2is}).
\]
The second-order term before averaging is
\(-e^{is}\cos^2(2s)/2\), whose first coefficient is \(-1/4\).
Hence
\[
 \E\operatorname{Re} W=-1/4,\qquad \E|V|^2=(1+b^2)/4,\qquad
 \E(\operatorname{Re} V)^2=(1-b)^2/8 .
\]
The expansion is uniform in \(t\), since
\(\|A_t\|_{\infty\to\infty}\le\pi/2\). Taylor expansion at one gives
\[
 \E|A_tT_\varepsilon|^p=
 1+\frac p9\sin^2t\,(p\sin^2t-3)\varepsilon^2+O_p(|\varepsilon|^3).
\]
Multiplying by \((2/\pi)(2\sin t)^p\) and integrating, the coefficient
of \(\varepsilon^2\) has the sign of
\[
 pI_{p+4}-3I_{p+2}=\frac{p^2-12}{p+4}I_{p+2},
 \qquad I_s=\int_0^{\pi/2}\sin^s t\,dt ,
\]
where the identity follows by integration by parts.
This proves the final assertion.
\end{proof}

Does the circle still maximize \(\randommoment_p\) for every
\(3+10^{-4}<p\le2\sqrt3\)?

\subsection{A fractional seminorm on the circle}\label{sec:energies}
The Gagliardo seminorm weights pairs of points more heavily at
shorter separations. The weighted estimate \eqref{eq:weighted}
therefore applies throughout the range of
Corollary~\ref{cor:random}.

Write \(\mathbb T_L=\R/L\Z\) and let \(d_L\) be its shorter
arclength distance. For \(0<s<1\) and \(1\le p<\infty\), put
\[
 [f]_{s,p}^p=\iint_{\mathbb T_L^2}
 \frac{|f(t)-f(v)|^p}{d_L(t,v)^{1+sp}}\,dt\,dv .
\]
\begin{corollary}\label{cor:fractional}
For \(n\ge2\), \(0<s<1\), \(1\le p\le3+10^{-4}\) and every
Lipschitz map \(f:\mathbb T_L\to\R^n\),
\begin{equation}\label{eq:fractional}
 [f]_{s,p}^p\le
 \left(2L\int_0^{L/2}\frac{c_L(u)^p}{u^{1+sp}}\,du\right)
 \|f'\|_\infty^p .
\end{equation}
The constant is sharp. The nonconstant extremizers are exactly
the circles traversed once at constant speed.
\end{corollary}
\begin{proof}
For a unit-speed map, symmetry and the substitution \(v=t+u\)
modulo \(L\) give
\[
 [f]_{s,p}^p=2L\int_0^{L/2}D_p(u)u^{-1-sp}\,du .
\]
Apply \eqref{eq:weighted} with \(w(u)=u^{-1-sp}\).
The integral is finite since \(p(1-s)>0\).

For nonconstant \(f\) divide by \(\|f'\|_\infty\), so that
\(|f'|\le1\) almost everywhere. Put \(b=(1-|f'|^2)^{1/2}\)
and choose \(t_0\) with \(\int_0^{t_0} b=\tfrac12\int_0^L b\).
Let \(h(0)=0\) and take \(h'=b\) before \(t_0\) and \(h'=-b\)
afterwards. Then \(h(L)=0\) and \((f,h)\) is a unit-speed loop
whose chords dominate those of \(f\). Equality forces
\(h(t)=h(v)\) for almost every pair, so \(h\) is constant by
continuity and the unit-speed equality case applies.
\end{proof}

\paragraph{A question for hypersurfaces.}
The chord Sobolev inequalities of Ba\^eta and Cai~\cite{BC} and
the fractional isoperimetric inequalities of Lin et al.~\cite{LYY}
and Frank et al.~\cite{FILYY} led us to ask whether
Theorem~\ref{th:main} has a natural analogue for closed hypersurfaces.
For a curve, arclength specifies both the separation
of the endpoints and the measure used to average over chords.
We have yet to find a natural analogue of these two choices
that recovers \(D_p(u)\) for plane curves and makes the sphere
a maximizer among hypersurfaces of fixed area.

\subsection{Pair interactions}\label{sec:potentials}
Abrams et al.~\cite[Theorem~4.1]{AbramsEtAl2003} use convexity
in the squared distance. Corollary~\ref{cor:space} allows convexity
in the cubed distance for continuous potentials.

Suppose that \(V(r,u)\) is continuous
on \(0\le r\le u\le L/2\) and that \(x\mapsto V(x^{1/3},u)\)
is convex and strictly decreasing on \([0,u^3]\) for each \(u>0\).
Among closed unit-speed curves of length \(L\) in \(\R^n\),
\(n\ge2\), the circle traversed once uniquely minimizes
\[
 \frac1{L^2}\iint_{\mathbb T_L^2}
 V\bigl(|\gamma(t)-\gamma(v)|,d_L(t,v)\bigr)\,dt\,dv .
\]
In fact, at each fixed separation Jensen's inequality gives
\[
 \frac1L\int_0^L V\bigl(|\gamma(t+u)-\gamma(t)|,u\bigr)\,dt
 \ge V\bigl(D_3(u)^{1/3},u\bigr)\ge V\bigl(c_L(u),u\bigr).
\]
The last step is strict for every noncircular curve by
Corollary~\ref{cor:space}. Integrate against \(2\,du/L\).

For example, \(V(r)=\exp(-(r/R)^q)\), \(R>0\), occurs in
models of interacting particles \cite[(3)]{DB} and as a connection
function in random geometric graphs \cite[(1)]{DettmannGeorgiou}.
For \(2<q\le3\) it is convex in \(r^3\) and strictly concave
in \(r^2\) near zero. For this family the exponent three
is sharp if the potential may be multiplied by a positive continuous
factor depending on \(u\). Indeed, for \(q>3\) take an ellipse
from Section~\ref{sec:sharp}. At \(u=L/2\) its mean potential
equals \(1-R^{-q}D_q(u)+O(R^{-2q})\), strictly below the circular
value for large \(R\). By continuity the inequality persists on an
interval. Adding a sufficiently large nonnegative bump supported
there to the constant weight one reverses the energy comparison.

If \(V\) is independent of the separation, \eqref{eq:weighted}
gives a further extension. Let \(V(r)=\Phi(r^p)\),
\(0<p\le3+10^{-4}\), where \(\Phi\) is convex, strictly decreasing
and \(C^1\) on \([0,(L/2)^p]\). Denote the preceding energy by
\(\mathcal E_V\) and let \(C\) be the circle of length \(L\).
The supporting line at the circular chord gives
\[
 \mathcal E_V(\gamma)-\mathcal E_V(C)
 \ge \frac2L\int_0^{L/2}
 [-\Phi'(c_L(u)^p)]\,[c_L(u)^p-D_p(u)]\,du\ge0 ,
\]
where convexity makes the weight \(-\Phi'(c_L(u)^p)\) nonincreasing.
Since \(c_L(u)\le L/\pi<L/2\), strict decrease and convexity give
\(\Phi'(c_L(u)^p)<0\). Equality again characterizes the circle.

\section*{Origin of the problem and use of AI}
This work grew out of Yang's search for a new proof of an
elementary result in probability. Yang compared the normalized
chord vector with the unit tangent at the midpoint of the arc.
A Fourier estimate then gave the mean chord inequality for
\(0<p\le12/5\) from the quadratic case.
The argument appears in a
\href{https://tianbaidi.github.io/papers/mean-chords/mean-chords.pdf?draft=1}{short note}
dated 1 December 2026. We then tried to reach \(5/2\), the local
threshold reported in \cite{EFH}. In revisiting that calculation,
we found that the second variation along ellipses changes sign
at \(p=3\) for half-perimeter chords.

With the help of OpenAI's GPT-6.2 Astra, Huang obtained a
computer-assisted proof of Theorem~\ref{th:main}. Yang then
sought a geometric proof that would dispense with the
computational certificates. We used GPT-6.2 Astra to test
conjectures, find counterexamples to proposed estimates,
develop the geometric constructions and draft the manuscript.

On 3 December 2026 we announced a proof without computational
certificates on
\href{https://tianbaidi.github.io/papers/mean-chords/}{Yang's webpage}
and added the full statement the next day.
On 31 December we posted our
\href{https://tianbaidi.github.io/papers/mean-chords/mean-chords-2026-12-31.pdf}{first joint manuscript}
to invite comments on the proof. With the assistance of OpenAI's
Codex, Huang formalized the nine numbered results of that version
in Lean. The code is available on GitHub at
\href{https://github.com/Tianbaidi/Mean-Chord-Inequality-Lean}{\texttt{Tianbaidi/Mean-Chord-Inequality-Lean}}.

In preparing the present version, we used Codex to develop the
extensions, check calculations and revise the exposition.
We take full responsibility for the contents of this paper.

\end{document}